\documentclass[11pt,a4paper]{article}
\usepackage[margin=28mm,headheight=15pt,headsep=7mm,footskip=12mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools,enumitem}
\usepackage{booktabs,tabularx,array,xcolor,graphicx,fancyhdr,tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\definecolor{ink}{HTML}{163557}
\definecolor{accent}{HTML}{006964}
\definecolor{faint}{HTML}{F0F6F7}
\usepackage[pdfencoding=auto,colorlinks,linkcolor=ink,citecolor=accent,urlcolor=accent,
pdftitle={Finite planar Vietoris-Rips complexes are wedges of spheres componentwise},
pdfauthor={Tonghao Guan}]{hyperref}
\usepackage{titlesec,longtable}
\titleformat{\section}{\large\bfseries\color{ink}}{\thesection.}{0.6em}{}
\titleformat{\subsection}{\normalsize\bfseries\color{accent}}{\thesubsection}{0.6em}{}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}
\setlist{topsep=4pt,itemsep=2pt,leftmargin=*}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\Cl}{\operatorname{Cl}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\VR}{\operatorname{VR}}
\newcommand{\code}[1]{{\small\texttt{#1}}}
\begin{document}
\thispagestyle{plain}
\noindent{\sffamily\small\bfseries\color{accent}TOPOLOGICAL COMBINATORICS \quad / \quad PREPRINT \quad / \quad 4 JANUARY 2027}
\par\medskip
\noindent{\LARGE\color{ink}\bfseries Finite planar Vietoris--Rips complexes\\[3pt] are wedges of spheres componentwise\par}
\medskip
\noindent Human contributor: Tonghao Guan\par
\noindent Contact: \href{mailto:moganszimbardo@gmail.com}{moganszimbardo@gmail.com}\par
\bigskip
\noindent\textbf{Abstract.}
For every finite subset of $\R^2$ and positive radius, each nonempty connected component of the Vietoris--Rips complex is homotopy equivalent to a finite wedge of positive-dimensional spheres (possibly the empty wedge, a point). This holds for both strict and closed thresholds. The result concerns the finite case only; arbitrary infinite planar point sets are not handled. At a longest edge we exhibit two collapsible
subcomplexes, one before and one after the edge is added. The new quotient
splits as a wedge of a retract of the old quotient and terms carried by
induced subgraphs. In a minimal counterexample some induced term must use
every vertex. Its geometry allows any prescribed vertex to be made an end
of a longest edge without changing the graph. This forces a quasi-line
graph with no independent triple. An order lemma for two cliques excludes
homogeneous pairs, and the remaining possibilities reduce to powers of
cycles. To control the retract we prove a recognition criterion using
spherical bases over an integral free group ring and an explicit map
between universal covers. We give a finite example in which a stronger
retraction assertion fails.
\par\medskip
\noindent{\small\emph{Status.} Primarily AI-generated mathematical manuscript for scrutiny.
The proof below uses classical theorems with the hypotheses indicated.
Appendix~\ref{sec:ledger} distinguishes the accompanying Lean proofs,
prior replay records, and checks of the present text. No claim of
priority or external human review is made. The contributor has not yet independently checked and understood the complete proof.}
\tableofcontents
\clearpage
\section{Statement and strategy}\label{sec:main}

For a finite $V\subset\R^2$, a number $r>0$ and
$\triangleleft\,\in\{<,\le\}$, let $G$ have vertex set $V$ and an
edge $xy$ for distinct $x,y$ when
\[
 \sqrt{(x_1-y_1)^2+(x_2-y_2)^2}\ \triangleleft\ r .
\]
Write $\VR_{\triangleleft}(V,r)=\Cl(G)$ for its flag complex, including
the empty face. We use the ordinary geometric realization
\[
 |K|=\left\{t\in[0,1]^V:\ \sum_{x\in V}t_x=1,\
                  \{x:t_x>0\}\in K\right\}.
\]
Thus a crossing of two drawn segments induces no identification.
A point of $|K|$ is joined linearly to any vertex in its support.
For a graph component the points supported there form a closed and open
subspace. Consequently nonemptiness and connectedness mean precisely
that some vertex can reach every vertex by a finite edge path.

\begin{theorem}\label{thm:main}
If $V\ne\varnothing$ and $G$ is connected, then for some finite list
$n_1,\dots,n_s$ of positive integers,
\[
       |\VR_{\triangleleft}(V,r)|\simeq\bigvee_{i=1}^s S^{n_i}.
\]
An empty list means a point. The conclusion holds for both conventions
without any condition on coincident distances, position or dimension
of the complex.
\end{theorem}

The spheres are ordinary Euclidean unit spheres, with one chosen point
of each identified in the quotient of their disjoint union.
The equivalence is an ordinary homotopy equivalence. Call a space
\emph{good} if it has the homotopy type of a finite disjoint union of
these bouquets, including the empty union. A complex is good when its
realization is. By the component observation this formulation also
handles disconnected inputs, including the empty set.

The question occurs in \cite[Problem 7.3]{AFV},
\cite[Question 9]{ABV} and \cite[Conjecture 1.2]{SK} with related
scope conventions. In particular, the general formulations in these references do not require finiteness. Theorem~\ref{thm:main} proves the finite case componentwise, not the full problem. We use finiteness both in the geometry and in the
choice of a minimal obstruction. No conclusion for infinite sets is intended.
The free fundamental group theorem~\cite[Cor.~3.2]{Chambers} is a known input.
Freeness alone would be insufficient for arbitrary complexes, as the cup
square on $\mathbb{CP}^2$ shows.

\subsection{Where the proof needs the plane}
Think of removing a unique longest edge $uv$ in a generic drawing.
The graph before the removal is still our original abstract graph.
Let $Y$ be its complex and $X$ the complex without the edge. The new
simplices in $Y$ consist of $uv$ joined to its common link.
Each half of the lens of common neighbors is a clique.
A conical link or a link with no edge across the two halves reduces
to elementary collapses, a single edge or a single disk. The disk uses
freeness \emph{after} attachment (Section~\ref{sec:recognition}).

The main issue is a link with a cross edge and no cone point.
Theorem~\ref{thm:cut} isolates a subcomplex $Q$ with the same trace
$I$ on the two parts collapsed. In schematic form the calculation is
\[
 X/T\ \cong\ (Q/I)\vee(J/T),\qquad
 Y/S\ \cong\ (Q/I)\vee\bigvee_f Z_f/(S\cap Z_f).
\]
Here $T,S$ and the traces $S\cap Z_f$ collapse to points. Each $Z_f$
is an induced subcomplex. The retraction used on the left is the
pinch onto $Q/I$. The right side requires a partition of faces outside
$S$, including control over their boundaries. Appendix~\ref{sec:control}
illustrates the risk in replacing a piece by its induced hull.

Choose a counterexample first by vertex count, then by edge count.
The deletion has fewer edges and each proper induced graph has fewer
vertices. Once we know that a retract of a good finite complex is good,
the only way this induction can fail is for a color $f$ to use every
vertex. This need not itself be a contradiction. Instead it supplies a
direction of motion at each vertex preserving the nonedges. Redrawing
separately for each prescribed vertex makes the constraints on the ends
of a longest edge apply to \emph{every} vertex. An independent induction
for graphs covered by two cliques (Section~\ref{sec:two}) removes a
possible obstruction to using the graph structure theorem. Sections
\ref{sec:move} and~\ref{sec:graph} finish the proof.

We regard a vertex as seeing itself and its neighbors.
The closed star of a vertex $a$ consists of the faces $\sigma$
such that $\sigma\cup\{a\}$ is a face. In a flag complex this says that
$a$ sees the whole face. We use subcomplex notation also for the
corresponding subspaces and their topological quotients.

\section{Recognizing a bouquet from its cover}\label{sec:recognition}

The single-edge splitting will leave us a homotopy retract. We prove
the needed permanence property here, independently of the geometry.
Throughout, homology without coefficients means ordinary integral
singular homology. We use its cellular computation for CW complexes.
The module structure on homology always comes from the left action
by deck transformations.

\subsection{The comparison map}

Call a class in $H_j(E)$ \emph{spherical} if it is $a_*[S^j]$ for
some $a:S^j\to E$, with a fixed generator on the source.

\begin{proposition}[Recognition]\label{prop:recognition}
Let $A$ be a connected finite CW complex with free fundamental group.
Let $q:E\to A$ be its universal covering, $F$ its deck group and
$R=\Z[F]$. Suppose for each $j\ge2$ the left $R$-module $H_j(E)$
has a finite basis of spherical classes. Then there is a homotopy
equivalence $f:W\to A$ with $W$ a finite bouquet. Its higher sphere
summands correspond to the given bases, and the comparison on the
covers carries the chosen lifts of those spheres to representatives
of precisely those basis vectors.
\end{proposition}

\begin{proof}
Both $A$ and its coverings have their actual CW topologies. We
detail the lifting assertion below. In particular $E$ has no cells
above $\dim A$. Since $F$ is finitely generated, all the following
lists together are finite. Choose $e\in E$ and put $a=q(e)$. For each
member $s$ of a free basis of $F$, choose a path from $e$ to $se$.
Its projection is a loop at $a$. For each member $b_{ji}$ of the
specified basis of $H_j(E)$ choose a representative
$h_{ji}:S^j\to E$ based at $e$. To impose the basepoint, take a path
from the value at the sphere mark to $e$ and extend that homotopy
of the mark over the sphere. Homotopy invariance preserves the
unbased homology class.

Form $W$ with mark $w$, one circle for each $s$ and one $j$-sphere
for each $b_{ji}$. On circles take the projected paths and on higher
spheres take $qh_{ji}$. These maps agree at the marks, hence descend
to a single continuous map $f:W\to A$ with $f(w)=a$.
For the empty list take $W=\{w\}$. Define
\[
 P=\{(z,u)\in W\times E:f(z)=q(u)\},\qquad
 p(z,u)=z,\quad g(z,u)=u .
\]
\begin{center}
\begin{tikzpicture}[>=Stealth,inner sep=3pt]
\node (p) at (0,1.2) {$P$};\node (e) at (3.1,1.2) {$E$};
\node (w) at (0,0) {$W$};\node (a) at (3.1,0) {$A$};
\draw[->] (p)--node[above] {$g$}(e);
\draw[->] (p)--node[left] {$p$}(w);
\draw[->] (e)--node[right] {$q$}(a);
\draw[->] (w)--node[below] {$f$}(a);
\node[anchor=west,align=left,text=accent] at (4.2,.6) {$qg=fp$\\[2pt]$\gamma(z,u)=(z,\gamma u)$};
\end{tikzpicture}
\end{center}
Here $p$ and $q$ are surjective coverings by pullback of local
trivializations. The horizontal map $g$ is a continuous equivariant
map. We require no covering property of $g$.

\smallskip\noindent\textbf{Fundamental groups.}
For loops traversed from left to right, the endpoint of the lift
starting at $e$ determines a homomorphism
$\pi_1(A,a)\to F$ by assigning $\gamma$ to endpoint $\gamma e$.
Indeed the lift of the second loop is translated by the first
endpoint transformation. Every endpoint occurs by path connectedness
of $E$, and equality of endpoints implies a homotopy rel endpoints
in $E$ and hence downstairs. The homomorphism is an isomorphism.
Its composite with $f_*$ takes the free generators of
$\pi_1(W,w)$, given by the circles by van Kampen, to the selected
free basis. Thus $f_*$ is an isomorphism. In particular each
$(w,\gamma e)$ is joined in $P$ to $(w,e)$ by a lifted loop. Every
point of $P$ joins this fiber by lifting a path in $W$. A loop in $P$
projects under $p$ to a loop killed by $f_*$ since $E$ is simply
connected. Injectivity for $f_*$ and then for the covering $p_*$ on
$\pi_1$ proves that $P$ is simply connected.

\smallskip\noindent\textbf{The induced homology map.}
Give $W$ a single vertex, one edge per circle and one cell per
higher sphere with constant attaching map. Upstairs the lifted graph
accounts for all cells in dimensions zero and one. In degrees $j\ge2$
the cellular differentials from the lifted $j$-cells are zero since
each is attached at a vertex. In particular the two-cells have zero
boundary even as chains in the lifted graph. One chosen lift of each
$j$-sphere therefore gives an $R$-basis of $H_j(P)$, since all lifts
are its distinct $F$-translates. A specific choice, with $\iota_{ji}$
denoting inclusion into the bouquet, is
\[
 \widehat h_{ji}(x)=(\iota_{ji}(x),h_{ji}(x))\in P .
\]
This is a lift because $f\iota_{ji}=qh_{ji}$ pointwise. Orient each
cell by its sphere generator. Naturality of singular homology gives
\begin{equation}\label{eq:map}
 g_*\,(\widehat h_{ji})_*[S^j]
       =(g\widehat h_{ji})_*[S^j]
       =(h_{ji})_*[S^j]=b_{ji}.
\end{equation}
As $g(\gamma z)=\gamma g(z)$ for $z\in P$, the same equality holds
after translation on both sides. Thus the actual $g_*$ is an
isomorphism in all degrees at least two, including those with empty
bases. In degree one both groups vanish by simple connectivity.
Ordinary $H_0$ on each side is $\Z$ and $g_*$ takes the generator
of a point to that of a point. Both reduced degree-zero groups vanish.
When $W$ is a point, $F$ is trivial, $P$ is a point and the same
argument applies.

\smallskip\noindent\textbf{Two applications of Whitehead.}
The homological Whitehead theorem for simply connected CW spaces
\cite[Cor.~4.33]{Hatcher} applies to $g$. Choose the compatible points
$(w,e),e,w,a$. For $k\ge2$ both $p_*$ and $q_*$ on based $\pi_k$
are isomorphisms by covering theory \cite[Prop.~4.1]{Hatcher}. Hence
\[
                    f_*=q_*g_*(p_*)^{-1}
\]
is an isomorphism too. Together with the calculation on $\pi_1$
and connectedness this proves that $f$ is a weak equivalence. By
Whitehead's theorem \cite[Thm.~4.5]{Hatcher} on the two base CW
complexes, $f$ is a homotopy equivalence. There is no need to
descend a chosen homotopy inverse of $g$.
\end{proof}

\begin{remark}[CW structures used above]\label{rem:cw}
A finite abstract complex with the stated barycentric topology is
the usual finite CW realization, by compactness of its finitely
many closed simplices and Hausdorffness. A quotient by a subcomplex
is a finite CW space, allowing nonregular cells. An empty trace
leaves the space unchanged. Every path component is a subcomplex,
since each characteristic disk is path connected. Finite bouquets
at vertices have the displayed CW structures.

For any covering over such a finite CW base, lift each characteristic
disk once for every possible lift of its center. Interior images are
disjoint cells partitioning the total space, with boundaries in
lower skeleta. Total spaces are Hausdorff, by separation on the base
or separation of sheets. The compact disk images are the closures
of the corresponding cells. To check local finiteness, fix a sheet
over an evenly covered neighborhood $U$ of $x$. For each characteristic
map $\chi$, cover $\chi^{-1}(x)$ by finitely many connected relatively
open sets of its disk mapping into $U$. Shrink $U$ about $x$ to miss
the images of the compact complements of all these finite unions.
A lifted disk meeting the given sheet over the smaller neighborhood
maps at least one of the chosen sets entirely into the original sheet.
For a given nonempty set this determines the lift on the whole disk
by uniqueness. Only finitely many lifted disk images meet that
neighborhood upstairs. This gives closure finiteness by compactness.
If a subset pulls back to a closed set in each lifted disk, its
intersection with each closed disk image is compact and closed.
Their locally finite union is closed, proving the weak topology.
No finite-sheet restriction has entered.
\end{remark}

\subsection{Why the projective summand is free}

We include the group-ring argument so that no cancellation assumption
is implicit in the passage from a retract to a bouquet. This is the
special case of Bass's theorem~\cite{Bass} needed here. The tree
argument over a field follows the method of Hog-Angeloni~\cite{HA}.

\begin{lemma}\label{lem:bass}
Let $F$ be a finitely generated free group and $R=\Z[F]$.
Every direct summand $M$ of a finite free left $R$-module is finite free.
\end{lemma}

\begin{proof}
\emph{Reduction over a field.} Identify $k[F]^m$ with finitely
supported functions from the Cayley tree vertices to $k^m$ for a
field $k$, using left translations. Give edges length one and allow
midpoints. Translations act freely even at midpoints, since an edge
reversal would give an element of order two. Consider a dependent
list of nonzero vectors $x_i$. Take a nontrivial relation, expanded
as $\sum_{i,g}\lambda_{ig}\,g x_i=0$ with distinct pairs and nonzero
coefficients in $k$. Root the tree at $o$. Let $D$ be the greatest
depth of any support vertex of any term. Of terms reaching $D$,
choose one of largest support diameter, say $g_0 x_1$ of diameter $2r$,
ignoring its nonzero scalar.

For any finite nonempty support of diameter $2s$, the midpoint $c'$
of a diameter is the center of a containing ball of radius $s$.
Indeed a point farther from $c'$ would have distance greater than
$2s$ to at least one endpoint. At least one endpoint is reached
from $o$ through $c'$, so the maximum depth is $d(o,c')+s$.
Every point of maximum depth is reached through $c'$ by equality in
the triangle inequality. This also gives uniqueness of the center,
which must be halfway between the endpoints.

Let $c$ be the chosen center. Collect all terms having a support
vertex of depth $D$ reached through $c$. Such a term of radius $s$
has $s\le r$, and its center is on the same root path at depth
$D-s$. Thus the entire support is in the ball about $c$ of radius $r$.
For $s=r$ its center equals $c$. In particular no other term with
index $1$ was collected, by freeness of the action on centers.
In the collected sum every depth-$D$ value reached through $c$
cancels, as all contributors were collected. The resulting support
has diameter strictly below $2r$. Indeed equality when $r>0$ would
force a diameter with midpoint $c$ and one endpoint reached through
$c$ at depth $D$. For $r=0$ the sum is zero, assigned diameter $-1$.

Multiplying this sum on the left by $\lambda_{1g_0}^{-1}g_0^{-1}$
gives $x_1$ plus left multiples of other vectors. Replace $x_1$
by it, an invertible elementary operation. The total diameter strictly
decreases, while dependence persists. Iterating forces a zero vector.
Discarding zeros and continuing proves that any finitely generated
submodule has a finite basis. Over $\mathbb F_p$, crucially, the
elementary additions forcing a zero lift to invertible additions
over $R$ simply by lifting coefficients.

\emph{Integral step.} View $M$ inside $R^m$. It is generated by the
projections of the standard basis and is torsion free over $\Z$.
Choose a $\Q[F]$-basis $\ell_1,\ldots,\ell_b$ of $\Q\otimes_\Z M$
lying in $M$ by clearing integer denominators. The coinvariants
$M_F=M/\langle gx-x\rangle_{\Z}$ are a direct summand of $\Z^m$.
Rationalization commutes with the quotient, so the images of
$\ell_i$ are rationally independent and span a full lattice in
$M_F$. Minimize its positive finite index over all these choices.
Let $L=\sum R\ell_i$, free by rational independence. Clearing
denominators shows $M/L$ is a torsion abelian group.

If $M/L\ne0$, take $x+L$ of prime order $p$. Then $px\in L$ and
$px\notin pL$ by torsion freeness. Expanding $px$ in the $\ell_i$
therefore gives a nontrivial relation among their reductions in
$\mathbb F_p[F]^m$. Lift the preceding elementary operations, unless a
reduction is already zero. They preserve $L$ and its entire image in
$M_F$. One resulting basis member lies in $M\cap pR^m=pM$, the last
equality by projection. Divide that member by $p$ in $M$. We retain
a rational basis and the index decreases by a factor $p$ by rational
independence of the images. This contradicts minimality and proves
$M=L$.
\end{proof}

\subsection{Retractions and disk attachments}

\begin{proposition}\label{prop:retract}
Suppose $T$ is a finite CW space and $D$ is good.
If $i:T\to D$ and $r:D\to T$ satisfy $ri\simeq\id_T$,
then $T$ is good.
\end{proposition}

\begin{proof}
Each component of $T$ maps into a component of $D$ mapping back
to the first, by the homotopy. Treat one component and replace its
dominating space by a finite bouquet $D$. With basepoint transport
along the given homotopy, $i_*$ is split injective on $\pi_1$ and
$r_*$ is onto. By Nielsen--Schreier, $\pi_1(T)$ is free, and is
finitely generated. Write $q:E\to T$ for the universal cover and
$F$ for its deck group. Form the pullback
\[
 D_r=\{(v,u)\in D\times E:r(v)=q(u)\},\qquad
 \rho:D_r\to E,\quad \rho(v,u)=u .
\]
This regular cover of $D$ is connected by surjectivity of $r_*$.
It may have nontrivial fundamental group. Its fibers are free
transitive $F$-sets for the action on the second coordinate.
Lift the composite of a homotopy $\id_T\simeq ri$ with $q$, starting
at $\id_E$, to a homotopy $H:E\times[0,1]\to E$. By uniqueness of
path lifts $H(\gamma u,t)=\gamma H(u,t)$. Consequently
\[
  \sigma(u)=(i q(u),H(u,1))\in D_r,\qquad
  \rho\sigma\simeq\id_E
\]
are equivariant data.

For $j\ge2$, $H_j(D_r)$ has a finite free $\Z[F]$-basis of lifts of
the $j$-sphere summands, by the same cellular argument as above,
which allows cycles in the lifted graph. As $\rho_*\sigma_*=1$,
Lemma~\ref{lem:bass} gives a finite free basis for $H_j(E)$.
Every class there is spherical. Indeed it is the projection of a
finite integral sum of translated sphere classes. Move each projected
representative to a common basepoint by homotopy extension. Use
orientation reversal and the pinch map from one sphere to a finite
wedge to realize any such sum, including zero. Thus
Proposition~\ref{prop:recognition} applies. The splitting used here
is on homology. Arbitrary cellular chain groups of homotopy equivalent
models need not even have the same ranks.
\end{proof}

\begin{proposition}\label{prop:twocell}
Attaching a two-disk by a map of its boundary to a good finite CW complex
preserves goodness if the affected component has free fundamental group
after attachment.
\end{proposition}
\begin{proof}
First take a connected finite CW complex $U$ of dimension at most two
with free fundamental group $F$. Collapse a maximal tree in its
one-skeleton. The universal cover now has cellular chain modules
$C_2,C_1,C_0$ finite free over $R=\Z[F]$, with $C_0=R$.
The image of $\partial_1$ is the augmentation ideal by connectedness.
This ideal is free of finite rank by the augmented cellular chain
sequence of the Cayley tree of a free basis of $F$.
Thus $C_1\to\operatorname{im}\partial_1$ splits and
$\ker\partial_1$ is projective. Since $H_1$ upstairs vanishes,
$\partial_2:C_2\to\ker\partial_1$ is onto and also splits. Now
$H_2=\ker\partial_2$ is finite free by Lemma~\ref{lem:bass},
and its classes are spherical by the degree-two Hurewicz theorem.
All higher groups vanish, so Proposition~\ref{prop:recognition} applies.

Return to the affected component and replace it by a finite bouquet.
Disk attachment computes a homotopy pushout since $S^1\hookrightarrow
D^2$ is a cofibration. We may compose the attaching map with the
equivalence and then homotope it into the bouquet's one-skeleton
by cellular approximation. The result is a finite two-complex
wedged with the higher spheres. By van Kampen the two-complex has the
assumed free group. Apply the first paragraph. A commutator disk
on two circles gives the torus and explains the need for the
post-attachment condition.
\end{proof}

\begin{proposition}[Chambers, de Silva, Erickson and Ghrist]\label{prop:free}
Each component of a finite Euclidean plane Rips complex has free
fundamental group.
\end{proposition}
\begin{proof}
Restrict to its vertices. The largest edge length, including zero,
is strictly less than the least length of a missing pair, taken as
infinite if there are none. Choose an intermediate positive threshold
and rescale it to one. Thus the graph is unchanged with either
convention, and \cite[Cor.~3.2]{Chambers} applies.
\end{proof}

\begin{lemma}\label{lemma:glue}
Goodness of finite complexes and their subcomplex quotients is
preserved by finite wedges at marks, by adding an edge with prescribed
endpoints, and by union along a nonempty contractible subcomplex.
The join of two nonempty good finite complexes is good if one is connected.
\end{lemma}
\begin{proof}
All marks used here may be made vertices by subdivision before
quotienting, with a collapsed trace already a vertex. A homotopy
equivalence on a marked component can be made based by moving its
mark along a path and extending the homotopy. It is then a based
equivalence by the pointed CW Whitehead theorem. Wedge these maps,
keeping unmarked components separate. An added edge connects two
components into their wedge up to homotopy, or adds a circle within
a component, by moving its endpoints in the homotopy pushout.
Collapsing a nonempty contractible subcomplex is a homotopy equivalence
by homotopy extension. For the stated union, collapse the common
subcomplex to obtain the wedge of the corresponding quotients.

For a join $A*B$ take $A$ connected, with vertices $a,b$ in the two
spaces. Total barycentric masses on the two factors identify the
simplicial and topological joins. Collapse $A*\{b\}\cup\{a\}*B$,
a contractible union of two cones meeting along an interval.
The quotient is the reduced suspension of $A\wedge B$, where $\wedge$
denotes smash product. Replace $A$ by a based bouquet. Smashing with
a positive-dimensional sphere gives an iterated reduced suspension
of $B$. The first reduced suspension has the homotopy type of the
unreduced suspension by collapsing a meridian. For $c$ components this
is a wedge of their suspended bouquets and $c-1$ additional circles. To see this,
join their north poles by a tree and their south poles by another,
then collapse the two trees. Before collapse the first tree joins
components and each remaining edge contributes a circle. This also
handles singleton components.
\end{proof}

\section{Splitting at a single edge}\label{sec:local}

The purpose of this section is to separate a part inherited from the
old complex from pieces to which induction on the number of vertices
can apply. Two features matter. The inherited part need only be a
\emph{retract} after a collapse. The remaining parts must come from
\emph{induced} subgraphs, including their entire boundaries.

Take finitely many labelled points in the plane with distinguished
vertices $u=(0,0)$ and $v=(1,0)$. Write $d$ for Euclidean distance.
Suppose $uv$ is the only unordered pair at distance one and no further
vertex on the line $uv$ belongs to either closed unit disk about the
ends. Set
\[
 X=\operatorname{Cl}(d<1),\qquad Y=\operatorname{Cl}(d\le 1).
\]
We use complexes as families of faces, including the empty face.
For quotients and continuous maps we identify a complex with its
geometric realization. Say that $x$ \emph{sees} $y$ if $d(x,y)\le 1$,
including $x=y$, and that $x$ sees a set if it sees each member.
Thus $X$ consists of exactly the faces of $Y$ that do not contain
both ends.

The common neighbors of the ends, excluding the ends, lie in the
intersection of the two open unit disks, called the lens. A
\emph{cross edge} joins common neighbors on opposite sides of the
line $uv$. A vertex of the common-neighbor graph is an \emph{apex}
if it sees every vertex of that graph.

\begin{theorem}[Single-edge splitting]\label{thm:cut}
In the setting above, suppose there is a cross edge and there is no
apex. There are subcomplexes $Q,J,T$ of $X$, a subcomplex $S$ of $Y$,
and a finite, possibly empty family of connected induced subcomplexes
$Z_i$ of $Y$ with the following properties.
\begin{enumerate}
\item $T\subseteq J\cap S$ and $I:=Q\cap T=Q\cap S=Q\cap J$ is
nonempty. The complexes $T,S$ and all $A_i:=Z_i\cap S$ are nonempty
and collapsible.
\item Put $H=Q/I$. Inclusions on representatives give homeomorphisms
\[
 H\vee (J/T)\ \longrightarrow\ X/T,\qquad
 H\vee\bigvee_i (Z_i/A_i)\ \longrightarrow\ Y/S .
\]
All marks are collapsed points. The map $X/T\to Y/S$ induced by
$X\subseteq Y$ restricts to the identity between the two displayed
copies of $H$.
\item $H$ is a homotopy retract of $X$, and
$Y\simeq H\vee\bigvee_i Z_i$ with a vertex in each $A_i$ as mark.
Each actual inclusion $Z_i\hookrightarrow Y$ has a continuous
left inverse.
\end{enumerate}
\end{theorem}

Throughout the proof assume the cross edge exists and the apex does not. Choose a side of $uv$, called the
sign, and reflect in the line if necessary so the chosen side is
below. In this coordinate system the groups for that sign are
\[
\begin{array}{c|c|c}
 &\text{location}&\text{ends seen}\\ \hline
 M&\text{below}&u,v\\
 C&\text{above}&u,v\\
 W&\text{below}&u\text{ only}\\
 N&\text{below}&v\text{ only}.
\end{array}
\]
Changing sign exchanges $M,C$ and gives two other exclusive groups
$W,N$. Let $R$ consist of the vertices seeing neither end. A
\emph{mixed edge} for a sign joins $W$ to $N$. A \emph{triangle of
that sign} has one vertex each in $C,W,N$. These terms do not
impose an orientation on a simplex.

\subsection{Geometric restrictions}

\begin{lemma}\label{local:half}
Each closed half-plane bounded by the base line cuts out a clique in
the open lens, with all its distances strictly less than one.
Consequently, each common neighbor misses a vertex of the opposite half.
\end{lemma}
\begin{proof}
For lens points $(x,h),(y,j)$ with $h\ge j\ge 0$ we have $0<y<1$ and
\[
 (x-y)^2+(h-j)^2\le \max\{x^2,(1-x)^2\}+h^2<1 .
\]
Reflect to handle the lower half. The last assertion follows from
the absence of an apex.
\end{proof}

\begin{lemma}\label{local:remote}
Adjacent vertices exclusive to opposite ends lie on the same side of
the base. No vertex of $R$ sees both members of a cross edge, or all
three members of a triangle of either sign.
\end{lemma}
\begin{proof}
Write the exclusive vertices as $w=(x,h)$ seeing only $u$ and
$n=(z,k)$ seeing only $v$, so $x<1/2<z$. Suppose $hk\le 0$. If
$x<0$, then $d(w,n)>d(u,n)>1$. If $z>1$, reflect in the perpendicular
bisector and interchange the two ends. In the remaining case
\[
 d(w,n)^2=d(w,v)^2+d(n,u)^2-1+2x(1-z)-2hk>1 .
\]

For an upper common vertex $a=(x,h)$ choose a lower common vertex
$b=(s,-j)$ missing $a$. We show that any $q=(r,-t)$ in $R$ with
$t\ge 0$ misses $a$. If $r<0$ then $d(a,q)>d(u,q)>1$, and if $r>1$
use $v$. For $0\le r\le 1$ the nearer end is horizontally at most
$1/2$ away, so $t>\sqrt{3}/2$. The farther end of the base from $b$
in horizontal distance gives $j<\sqrt{3}/2$. Use the identity
\begin{equation}\label{local:weight}
\begin{aligned}
 d\bigl(a,(y,-k)\bigr)^2
 &= x^2+h^2+2hk-x\\
 &\quad +(1-x)(y^2+k^2)+x\bigl((1-y)^2+k^2\bigr).
\end{aligned}
\end{equation}
The weighted sum on the second line is greater than one for $q$ and
less than one for $b$. Thus $d(a,q)>d(a,b)>1$. A vertex in $R$
seeing a common vertex must therefore be strictly on its side,
which excludes the cross edge.

Finally, a vertex $q=(r,t)$ in $R$ seeing a triangle of the chosen
sign must have $t>0$. For its lower vertex $n=(z,-k)\in N$, $k>0$,
the inequalities $d(q,n)<1<|q|$ imply
$2rz\ge 2q\cdot n>|n|^2$. Since $0<z\le |n|$ and $|n|>1$, we obtain
$r>1/2$. The reflected argument using $w\in W$ gives $r<1/2$.
\end{proof}

\begin{lemma}[Six points]\label{local:six}
Let $c\in C$, $b\in M$ satisfy $d(c,b)>1$, and let $c,w,n$ form a
triangle of the chosen sign, with $w\in W$ and $n\in N$. Then
$d(b,w)<1$ and $d(b,n)<1$. Only the indicated six positions, the
unit base and their strict inequalities are needed.
\end{lemma}
\begin{proof}
First $w,n,b$ are extreme among all six points. The disks at
$v,u,c$, respectively, contain the other five points and exclude
the indicated one. The vertex $c$ is uniquely highest. To prove
extremality of $u,v$ we must avoid assuming either of the distances
to be proved. Temporarily omit $b$. Among these five points, $u,v$
are extreme by the disks at $n,w$, respectively. Thus the segments
$cw,cn$ meet the baseline strictly between $u$ and $v$. Indeed a
meeting at or beyond either end would put that end on a segment
from the other end to the meeting point. The segment $cb$ also
meets the open base, since both horizontal coordinates are in $(0,1)$.
In the convex hull of $c,w,n,b,v$, the section at height zero is
the interval spanned by $v$ and those three crossings. This follows
by intersecting the boundary edges with the line, since $c$ is the
only vertex of positive height. It excludes $u$. Exchanging the
ends gives the same conclusion for $v$.

All six vertices are therefore extreme.
In particular no three of the six are collinear. The chord $uv$
separates $c$ from $w,b,n$, so the boundary arc from $u$ to $v$
avoiding $c$ contains precisely these three intermediate vertices (Figure~\ref{fig:six}).

Translate the origin to $c$ for this paragraph. Along that arc,
$n$ cannot precede $b$. Otherwise the ray through $n$ meets the
chord $ub$ at $\lambda n$ for some $0<\lambda<1$, by the crossing
of diagonals of the convex quadrilateral $c,u,n,b$. But
\[
 2u\cdot n=|u|^2+|n|^2-|u-n|^2<|u|^2
 < |u|^2+|b|^2-|u-b|^2=2u\cdot b .
\]
Thus $2u\cdot z>|u|^2$ throughout $ub$, whereas
$2u\cdot(\lambda n)<|u|^2$. Interchanging $u,v$ and $w,n$ shows that
$w$ cannot follow $b$. Hence the order is $c,u,w,b,n,v$.

The diagonals $ub$ and $wn$ cross. The triangle inequalities through
their intersection give
\[
 d(u,n)+d(b,w)\le d(u,b)+d(w,n)<2 .
\]
Since $d(u,n)>1$, this gives $d(b,w)<1$. Similarly the crossing of
$vb$ and $wn$ gives $d(v,w)+d(b,n)<2$ and proves the other claim.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=4.15,>=Stealth,inner sep=1pt]
\coordinate (u) at (0,0);\coordinate (v) at (1,0);
\coordinate (c) at (.5,.23);\coordinate (b) at (.5,-.8);
\coordinate (w) at (.1,-.5);\coordinate (n) at (.9,-.5);
\filldraw[fill=faint,draw=ink] (c)--(u)--(w)--(b)--(n)--(v)--cycle;
\draw[ink] (u)--(v);\draw[accent,dashed] (c)--(b);
\draw[accent,thick] (u)--(b)--(v) (w)--(n);
\draw[ink,densely dotted] (w)--(c)--(n);
\foreach \i/\j in {u/left,v/right,w/left,n/right,c/above,b/below}
{\fill[ink] (\i) circle (.014) node[\j=3pt] {$\i$};}
\begin{scope}[xshift=1.69cm]
\draw[ink] (0,0)--(1,0)--(.5,-.866025)--cycle;
\fill[accent,opacity=.08] (0,0)--(.5,-.866025)--(.1,-.5)--cycle;
\draw[accent,thick] (0,0)--(.5,-.866025);
\draw[ink,densely dotted] (.1,-.5)--(.5,.23)--(.9,-.5)--cycle;
\draw[accent,dashed] (.1,-.5)--(.5,-.8);
\foreach \x/\y/\i/\j in {0/0/u/left,1/0/v/right,.1/-.5/w/left,.9/-.5/n/right,.5/.23/c/above,.5/-.8/b/right,.5/-.866025/p/below}
{\fill[ink] (\x,\y) circle (.014) node[\j=3pt] {$\i$};}
\end{scope}
\end{tikzpicture}
\caption{Left, the six-point order when $b$ misses $c$. The two
diagonals from the ends to $b$ cross $wn$. Right, the auxiliary
base $up$ on the same example. The second application of the lemma
arises in a different case, when $b$ misses $w$.}
\label{fig:six}
\end{figure}

\begin{lemma}[An auxiliary equilateral vertex]\label{local:tip}
Put $g=\sqrt 3$ and $p=(1/2,-g/2)$. The point $p$ is strictly within
unit distance of every point of $M$, and strictly farther than one
from every point of $C$. For $w=(x,-h)\in W$ and $n=(z,-k)\in N$,
\[
 gx<h,\qquad k<gz .
\]
If $wn$ is an edge, $d(p,w)<1$ and $d(p,n)<1$.
\end{lemma}
\begin{proof}
For $b=(s,-j)\in M$, $|s-1/2|<1/2$ and $0<j<g/2$, so
$d(p,b)^2<1/4+3/4$. For $a\in C$, take $b$ missing $a$ and
compare $b$ with $p$ in \eqref{local:weight}. The weighted sum
for $p$ is exactly one, and $g/2>j$, whence $d(a,p)>d(a,b)>1$.

Now $2x<|w|^2<|w|$. For $x>0$ squaring gives $3x^2<h^2$, and
for $x\le 0$ the claim $gx<h$ is immediate. Put $\rho=|n|$.
We have $1<\rho<\rho^2<2z<4z^2$, giving $k<gz$.
Cauchy--Schwarz gives $z+gk\le 2\rho$. Consequently
\[
 \begin{aligned}
 g\bigl(\rho(x+gh)-2(xz+hk)\bigr)
 &=(h-gx)(2z-\rho)+2h(2\rho-z-gk)>0.
 \end{aligned}
\]
For an edge $wn$ we also have
\[
 2(xz+hk)>|w|^2+\rho^2-1>\rho |w|^2,
\]
since $(\rho-1)(\rho+1-|w|^2)>0$. Thus
$|w|^2<x+gh$, or $d(p,w)<1$. Reflection in the perpendicular
bisector fixes $p$ and exchanges the roles of the ends, giving the
estimate for $n$.
\end{proof}

\begin{lemma}[Two coordinate frames]\label{local:two}
For every triangle $c,w,n$ with $c\in C$, $w\in W$, $n\in N$ and every $b\in M$,
the vertex $b$ sees at least two of $c,w,n$.
\end{lemma}
\begin{proof}
If $b$ misses $c$, use Lemma~\ref{local:six}. If $b$ sees $c,w$
there is nothing to show. Suppose then that $b$ misses $w$. Use the
isometry
\[
 (x,y)\longmapsto \bigl((x-gy)/2,\,(-gx-y)/2\bigr)
\]
which sends $u,p$ to $(0,0),(1,0)$. Lemma~\ref{local:tip} puts
$w,b$ in the new open lens. The image of $w$ is above the new base
by $gx<h$. That of $b$ must be strictly below, since $b$ misses $w$
and Lemma~\ref{local:half} applies to the closed upper half of this
lens. The image of $c$ is below since both its original coordinates
are positive, and it sees $u$ but misses $p$. The image of $n$ is
below by $k<gz$, and it sees $p$ but misses $u$. All these distance
comparisons are strict. Now $w,c,n$ still form a triangle, so
Lemma~\ref{local:six} for the new base, with $w$ as the upper common
vertex, gives both $bc$ and $bn$. The point $p$ is used only for this
coordinate change.
\end{proof}

\subsection{The common piece and its boundary}

Let $P$ be the union of the two closed stars of $u,v$ in $Y$. Here
the closed star of a vertex $b$ consists of faces $F$ for which
$F\cup\{b\}$ is a face. In a clique complex this is equivalent to
$b$ seeing $F$. Define the following families of faces.
\begin{itemize}
\item $Q$ consists of the faces of $X$ containing no cross edge and
no triangle of either sign.
\item Start $S$ with $P$. For each sign add all faces of $Y$ contained
in $M\cup C\cup W\cup N$ and seen by at least one vertex of $M$.
\item Set $I=Q\cap S$ and $J=(X\cap S)\cup (X\setminus Q)$.
\end{itemize}
The definition of $S$ includes faces with no upper common vertex
in the chosen frame. This is important for its intersections with
other pieces.

\begin{lemma}\label{local:interface}
A face $F$ of $Y$ outside $S\cup Q$ has a unique sign for which it
lies in $M\cup C\cup W\cup N$ and contains a triangle of that sign.
It contains no vertex of $M$. Every subface of $F$ belonging to
$Q$ belongs to $I$. In particular $Q,S,I,J$ are subcomplexes and
\[
 X=Q\cup J,\qquad Q\cap J=I .
\]
\end{lemma}
\begin{proof}
The face avoids $u,v$ because it is outside $P$, so it is in $X$.
As it is outside $Q$, it contains a cross edge or a triangle.
Lemma~\ref{local:remote} excludes vertices of $R$. Without both
kinds of exclusive vertices an end would see the entire face.
All its exclusive vertices have the same sign by
Lemma~\ref{local:remote}. This determines the claimed sign, and
there must be a member of $C$ by the cross edge or triangle.
No member of $M$ can be present, since it would see $F$.

Fix $c\in F\cap C$ and choose $b\in M$ missing $c$. Each exclusive
vertex of $F$ forms a triangle with $c$ and any exclusive vertex
of the other kind in $F$. Lemma~\ref{local:two} therefore gives
a \emph{single} $b$ seeing all the exclusive vertices. For a subface
in $Q$, either some exclusive kind is absent and the subface belongs
to $P$, or both occur and $C$ must be absent. In the latter case $b$
sees that entire subface, putting it in $S$ as well.

The families $Q,S,I$ are downward closed by definition. For a face
of $J$ already in $S$, all its subfaces lie in $X\cap S$.
For any other face of $J$, the preceding argument handles every
subface in $Q$, while those outside $Q$ automatically belong to $J$.
The two identities follow immediately.
\end{proof}

Choose a cross edge $ad$ and take $D$ to consist of the two
simplices $uad,vad$ with all their faces. Thus $D\subseteq X\cap P$.
Put $T=I\cup D$. It follows that
\[
 T\subseteq J\cap S,\qquad Q\cap T=I=Q\cap S .
\]
In particular $u\in I$. The two triangles in $D$ cap the cycle
$u,a,v,d,u$ without introducing the edge $uv$ in $X$.

\begin{lemma}\label{local:collapse}
Both $S$ and $T$ are collapsible. In any finite clique complex the
union of the closed stars of the vertices of a nonempty clique is
also collapsible.
\end{lemma}
\begin{proof}
For the last assertion let $B$ be the clique. Group faces of the
union according to the set $E=F\setminus B$. For each nonempty
$E$ occurring, choose $b_E\in B$ seeing $E$. This vertex sees all
of $B$, so the faces with this $E$ pair up by inserting or removing
$b_E$. Process groups in decreasing order of $|E|$. In a group,
remove the pairs in decreasing order of the size of the face
omitting $b_E$. At each step this lower face is nonempty and its
only remaining proper coface is its partner. Indeed a larger outside
set has already been processed, and every other proper coface in
the group has a strictly larger lower face in its pair. Thus these
are elementary collapses. The remaining simplex on $B$ collapses
to a vertex. This applies to $P$ with $B=\{u,v\}$ in $Y$.

For $S\setminus P$, every face contains both exclusive kinds for
a unique sign and has a witness in $M$ seeing it. For that sign
group faces by $E=F\setminus M$, and choose $b_E\in M$ seeing $E$.
Toggling $b_E$ preserves the group, since $M$ is a clique and both
exclusive kinds remain present. No coface can change sign or lie
in $P$. The same order of elementary collapses reduces $S$ to $P$.

For $T\setminus P$ all such faces lie in $I$. They contain both
exclusive kinds and no member of $C$, by membership in $Q$.
Toggling $b_E$ preserves membership in $Q$, since it creates neither
a cross edge nor a triangle of either sign. This reduces $T$ to
$(Q\cap P)\cup D$. A face here containing a vertex exclusive to $u$
lies in $Q\cap P$ and must be seen by $u$. It cannot contain $v$,
and inserting $u$ keeps it in $Q\cap P$. Delete each such exclusive
vertex by pairing faces containing it via toggling $u$, again in
decreasing order of lower face size. Do the same for $v$. No vertex
of $R$ occurs. Of the common vertices, delete those other than $a,d$
by toggling the chosen vertex $a$ or $d$ on their own side.
Indeed any face containing a vertex being deleted is outside $D$
and in $Q$, so has no common vertex of the opposite side. The
insertion is legal by Lemma~\ref{local:half} and leaves that face
in $Q\cap P$. What remains is $D$, a cone with apex $a$.
\end{proof}

\subsection{Induced complexes indexed by colors}

For a fixed sign call $C,W,N$ the outer groups. An outer vertex is
active if it occurs in a triangle of that sign. Equivalently it
occurs in some face containing such a triangle, since it can then
replace the member of its own group in that triangle. Choose a
function
\[
 f:M\longrightarrow\{C,W,N\},\qquad C\in f(M),
\]
where the values stand for the three group labels. The \emph{central}
vertices are all members of $M$, together with $u$ if $N\notin f(M)$
and $v$ if $W\notin f(M)$. They form a nonempty clique $B_f$.
Keep the central vertices and precisely those active outer vertices
$x$ in group $L$ satisfying
\begin{equation}\label{local:keep}
 b\in M,\quad b\text{ misses }x
 \quad\Longrightarrow\quad f(b)=L .
\end{equation}
Define $Z_f$ to be the complex induced by $Y$ on these vertices.
The index records the sign as well as the function. Retain only
indices with $Z_f\not\subseteq S$.

\begin{lemma}\label{local:trace}
For each such index,
\[
 A_f:=Z_f\cap S
     =\bigcup_{b\in B_f}\operatorname{st}_{Z_f}(b),
\]
where the stars are closed. Thus $A_f$ is collapsible and $Z_f$
is connected.
\end{lemma}
\begin{proof}
Suppose $F\in Z_f$ is seen by $u$. If $u$ is central this suffices.
Otherwise there exists $b\in M$ with $f(b)=N$. The face has no
member of $N$, so \eqref{local:keep} and the clique property of
$B_f$ show that $b$ sees $F$. The same argument for $v$ uses $W$.
For $F\in Z_f\cap S$ outside $P$, both exclusive kinds occur, so
the witness required in the definition of $S$ belongs to $M$ for
this very sign. This gives one inclusion. Conversely, a face in a
central star lies in $P$ if the center is an endpoint or the face
contains an endpoint. Otherwise the center belongs to $M$ and the
support is in $M\cup C\cup W\cup N$, proving membership in $S$.
Apply Lemma~\ref{local:collapse} in the induced clique complex.
Every singleton of $Z_f$ belongs to $P$ and hence to $A_f$, proving
connectedness.
\end{proof}

\begin{lemma}\label{local:partition}
Every face of $Y$ outside $S$ belongs to exactly one of $Q$ and the
retained $Z_f$.
\end{lemma}
\begin{proof}
Let $F$ be outside $S\cup Q$. By Lemma~\ref{local:interface} its
vertices lie in the three outer groups of a unique sign, all three
groups occur, and each vertex is active. Each $b\in M$ misses at
least one member of $F$, since $F\notin S$. All members missed by
that $b$ belong to one group. Otherwise take two missed vertices
from different groups and any member of $F$ in the third group,
contradicting Lemma~\ref{local:two}. This forces the value of $f(b)$
and satisfies \eqref{local:keep}. Some $b$ misses a chosen vertex
of $F\cap C$ by Lemma~\ref{local:half}, so $C\in f(M)$. Thus $F$
belongs to this induced $Z_f$, and $F$ itself ensures retention.

Conversely a face in $Z_f$ outside $S$ avoids the ends and must meet
$W,N$, since otherwise an end would see it. If $C$ is absent, any
$b$ with $f(b)=C$ sees it by \eqref{local:keep}, a contradiction.
Thus it contains a triangle and is outside $Q$. Both its sign and
the entire function are forced as above.
\end{proof}

\begin{lemma}[When an induced piece is the whole complex]\label{local:forced}
If a retained $Z_f$ equals $Y$, then $f$ is constantly $C$.
For its sign there exists a triangle, every vertex other than the
ends belongs to $M\cup C\cup W\cup N$, and each member of $W\cup N$
is active and seen by all of $M$.
\end{lemma}
\begin{proof}
Both ends have to be kept, so neither $W$ nor $N$ is used as a
value. The vertex conclusions follow from the definition of the
kept set and \eqref{local:keep}. A face witnessing retention contains
the required triangle by the proof of Lemma~\ref{local:partition}.
\end{proof}

\subsection{Quotient maps on representatives}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:cut}]
Here is the quotient argument for both sides. Suppose $K$ is a
finite complex with subcomplex $A$ and a nonempty finite list of
subcomplexes $K_j$ each meeting $A$ in a nonempty realization. If
each face outside $A$ belongs to precisely one $K_j$, the map
\[
 \bigvee_j \bigl(K_j/(K_j\cap A)\bigr)\ \longrightarrow\ K/A,\qquad
 [x]_j\longmapsto [x]_A
\]
is a homeomorphism. It is continuous by the quotient construction.
A point off $A$ has a unique minimal supporting face, the set of
vertices with positive barycentric coordinate. Membership in any
subcomplex is determined by that face, giving bijectivity off the
marks. Precisely the marks go to the collapsed point. The source is
compact and the target Hausdorff, since the relation identifying a
closed subcomplex in a compact Hausdorff space has closed graph.

Apply this first with $(K,A)=(X,T)$ and pieces $Q,J$, using
Lemma~\ref{local:interface} and $I\subseteq T\subseteq J$. Apply it
again with $(K,A)=(Y,S)$ and pieces $Q,Z_f$, using
Lemmas~\ref{local:trace} and~\ref{local:partition}. Both traces on
$Q$ equal $I$ and contain $u$. Thus we obtain the two claimed
homeomorphisms, including the case with no retained color. Since
$T\subseteq S$, the induced map on these quotients sends the class
of every $q\in Q$ to the class of the same $q$. In particular the
first homeomorphism exhibits $H$ as a retract of $X/T$ by sending
$J/T$ to the mark.

For clarity, collapsing any nonempty collapsible subcomplex $A$ of
a finite complex $K$ gives a homotopy equivalence by the literal
projection $\pi:K\to K/A$. Extend a contraction in $A$ to a vertex
over $K$, starting at the identity, by the homotopy extension
property for a subcomplex. The final map factors as $h\pi$. Project
the homotopy to $K/A$ and descend it at every time, obtaining
$\operatorname{id}_{K/A}\simeq\pi h$. This descent is continuous
because $\pi\times\operatorname{id}_{[0,1]}$ is a closed surjection.
When the contraction fixes the chosen vertex, all these homotopies
are based. Such a contraction exists at the last vertex of the
collapse sequence, by the strong deformation retraction at each
elementary collapse.

Apply this to $T,S,A_f$ using Lemmas~\ref{local:collapse}
and~\ref{local:trace}. It gives the homotopy retraction from $X$
and, by wedging the based equivalences for the color pieces with
the identity on $H$, the claimed homotopy type of $Y$. Finally, let
$\rho_f:Y/S\to Z_f/A_f$ pinch all other summands to the mark,
$\pi_Y,\pi_f$ be the two projections and $\iota_f:Z_f\to Y$ the
inclusion. The representative formula gives the exact equation
\[
 \rho_f\pi_Y\iota_f=\pi_f .
\]
Composing $\rho_f\pi_Y$ with a homotopy inverse of $\pi_f$ gives
a map $Y\to Z_f$ restricting to a map homotopic to the identity on
$Z_f$. Extend that homotopy over $Y$ by the subcomplex homotopy
extension property. The final map is the asserted left inverse.
This argument applies specifically to the complexes defined by
\eqref{local:keep} with the stated activity and central conditions.
\end{proof}

\section{Plane threshold graphs covered by two cliques}\label{sec:two}

\begin{theorem}\label{thm:two}
If the vertices of a finite Euclidean plane threshold graph $G$ are
covered by two cliques, then $\operatorname{Cl}(G)$ is good.
\end{theorem}

This result will apply even when a homogeneous pair exhausts the
vertex set. Its induction is internal to a family of set systems.
Take a disjoint partition into cliques $A,B$ by assigning vertices in
the overlap to one side. With an empty side the conclusion
is immediate, so suppose both sides nonempty. In vector expressions
we write vertices for their positions in the plane. We use only the fact that
every edge is strictly shorter than every nonedge.

\subsection{Ordering the cross adjacencies}

\begin{lemma}\label{graph:orders}
There are linear orders on $A$ and $B$ for which the cross adjacency
matrix, with rows in $A$ and columns in $B$, has no ordered submatrix
$\left(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\right)$.
\end{lemma}

\begin{proof}
Draw an arrow $a\to b$ for each nonedge from $a\in A$ to $b\in B$.
Two arrows are incident if they share a source or a target. We use
components for this incidence relation.

For arrows $a\to b$ and $c\to d$, the vector $d-a$ has positive dot
product with each arrow vector $b-a$ and $d-c$. Indeed,
\[
\begin{aligned}
 2(d-a)\cdot(b-a)&=|d-a|^2+|b-a|^2-|d-b|^2>0,\\
 2(d-a)\cdot(d-c)&=|d-a|^2+|d-c|^2-|c-a|^2>0.
\end{aligned}
\]
Here distances within either clique may be zero. Two incident arrows
and any third arrow therefore have their directions in a common
\emph{open} semicircle. For common source $a$, take $d$ from the
third arrow, and for common target $d$, take $a$ from the third arrow.

We claim that the directions in any one component lie in an open
semicircle. On the unit circle take the union of those directions and
the shorter closed arcs joining the directions of incident pairs,
using a singleton for equal directions. Each arc is well defined and
avoids the antipode of every arrow direction, by the preceding
three-arrow observation. The union is compact and connected. Cut the
circle at the antipode of any direction of the component. In the
resulting angular coordinate the union is a closed interval whose
endpoints are arrow directions, since it is a finite union of arcs
with that property. If its length were at least $\pi$, it would
contain the antipode of its first endpoint. This proves the claim.

Choose orthonormal coordinates separately for each component so that
all its arrows have positive vertical coordinate. Within the component
order its sources and its targets separately by increasing horizontal
coordinate, breaking ties arbitrarily. Place components in any order
on $A$ and in reverse order on $B$. Each incident vertex belongs to a
unique component, and vertices with no arrow can be inserted anywhere.

Suppose rows $x<y$ and columns $z<w$ exhibited the forbidden pattern.
The arrows $x\to z$ and $y\to w$ belong to the same component by the
opposite block orders. In its coordinates put
\[
 d=z-x,\qquad t=w-y,\qquad a=y-x,\qquad b=w-z.
\]
Thus $d_2,t_2>0$ and $a_1,b_1\ge0$. The crossed differences
$d-a=t-b$ and $d+b=t+a$ both have norm strictly less than each of
$|d|,|t|$. Squaring gives
\[
 a\cdot d>0,\quad a\cdot t<0,\qquad
 b\cdot d<0,\quad b\cdot t>0.
\]
Consequently the horizontal vector $d/d_2-t/t_2$ has strictly
positive dot product with $a$ and strictly negative dot product with
$b$, which is impossible.
\end{proof}

\subsection{An induction on the columns}

We recall the gluing rule needed here. Suppose $K=X\cup Y$ is a
union of finite subcomplexes, $Y$ is contractible, $X$ is good,
and $L=X\cap Y$ is good and contained in a contractible subcomplex
$C\subseteq X$. Then $K$ is good. For empty geometric intersection this
follows by disjoint union. Otherwise collapse $C$ in the union. The
quotient is the wedge of $X/C$ and $Y/L$ at the collapsed points,
since $Y\cap C=L$. We have $X/C\simeq X$, and $Y/L$ is homotopy
equivalent to the unreduced suspension of $L$ by taking the homotopy
cofiber of $L\hookrightarrow Y$. Suspension preserves goodness here,
also for disconnected $L$. Indeed each suspended component contributes
its suspended bouquet, with one extra circle per component after the
first from identifying the two sets of suspension poles. This last
description follows by joining the north poles in a tree and the
south poles in a second tree, then collapsing the two disjoint trees.
Before collapse, one tree connects the components and each edge of
the other adds one circle up to homotopy.

\begin{lemma}\label{graph:rows}
Let $\mathcal E$ be a finite family of subsets of a finite linearly
ordered set $B$. Suppose that for every ordered pair $E,F\in\mathcal E$
there are no $i<j<k$ with
\[
 i,k\in E\setminus F,\qquad j\in F\setminus E .
\]
Then the complex $\mathcal D=\bigcup_{E\in\mathcal E}\Delta E$ is good.
\end{lemma}

\begin{proof}
The hypothesis passes to subfamilies and restrictions to fewer columns.
Induct on the number of columns, ignoring those that occur nowhere.
At most one actual vertex is immediate. Denote the first two actual
vertices by $1,2$. We shall find distinct $v,w$ among these such that
the link of $v$ lies in the closed star of $w$ in the deletion of $v$.

If every row containing $2$ contains $1$, take $v=2,w=1$.
Otherwise choose a row $F$ containing $2$ and missing $1$. Every
row $E$ containing $1$ but missing $2$ satisfies
$E\setminus\{1\}\subseteq F$, since an exception $k$ would give
the prohibited triple $1,2,k$. Thus any face of the link of $1$ can
be extended by $2$ in the deletion, either in its witnessing row if
that row contains $2$, or in $F$. Take $v=1,w=2$.

The deletion is generated by restricting all rows to the remaining
columns, and the link by restricting just the rows containing $v$.
Both are good by induction. Apply the gluing rule with $X$ the
deletion, $Y$ the closed star of $v$ and $C$ the indicated closed star
of $w$ in $X$. Both stars are cones.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:two}]
Take the rows $E_a=\{b\in B: a\sim b\}$ for $a\in A$.
They satisfy Lemma~\ref{graph:rows} in the orders of
Lemma~\ref{graph:orders}. Indeed, according to the order of two rows
exhibiting a prohibited triple, either columns $i,j$ or columns
$j,k$ give the forbidden submatrix.

The complex $\operatorname{Cl}(G)$ is the union of $\Delta B$ and
the union $Y$ of the closed stars of vertices of $A$.
Every nonempty collection of these stars has contractible
intersection, the closed star of the corresponding face of $A$,
by flagness. Thus $Y$ is contractible by the nerve lemma for finite
subcomplex covers. Its intersection with $\Delta B$ is precisely
$\bigcup_{a\in A}\Delta E_a$. Apply the gluing rule with
$X=C=\Delta B$.
\end{proof}

\section{A minimal obstruction and the choice of a longest edge}\label{sec:move}

A \emph{drawing with a strict gap} of a finite graph $G$ assigns distinct
points $p_x\in\mathbb R^2$ to its vertices so that, for some $R>0$,
\[
 \|p_x-p_y\|^2<R \quad\text{on edges},\qquad
 \|p_x-p_y\|^2>R \quad\text{on nonedges}.
\]
Here and below loops are immaterial. We count only edges with distinct
endpoints, and $N_G(x)$ and $N_G[x]$ denote the open and closed neighborhoods.
For either convention in the theorem, the largest squared length among
edges (including zero) is strictly less than the smallest squared length
among nonedges, with the latter taken as $+\infty$ if needed.
Choosing $R$ between them preserves the given graph. Conversely every such
drawing gives the same graph for both conventions at radius $\sqrt R$.

Call a graph bad if its clique complex fails to be good.
Suppose that some bad graph admits a drawing with a strict gap. Choose $G$
among \emph{all} such bad graphs to minimize
$(|V(G)|,|E(G)|)$ lexicographically. Thus every proper induced subgraph
has good clique complex, since we can restrict a drawing. Its realization
is the corresponding subspace of barycentric coordinates by extension by
zero. Also every graph on these same labels with fewer edges and admitting
a drawing with a strict gap has good clique complex, even if its drawing
is unrelated to the initial one. The graph $G$ is connected, since the
realizations of different components form a disjoint topological sum.
It has an edge, since discrete complexes are good.

\begin{proposition}\label{move:structure}
The graph $G$ has the following properties.
\begin{enumerate}
\item For each vertex $x$, its open neighborhood is the union of two
cliques, and $V(G)\setminus N_G[x]$ is a clique. In particular $G$ is
quasi-line and has no independent triple.
\item Every vertex has degree at least seven.
\item There are no distinct $x,y$ with $N_G[x]\subseteq N_G[y]$.
There are no disjoint nonempty cliques $A,B$ with $|A|+|B|\ge 3$ such
that each outside vertex sees all or none of $A$ and, independently,
all or none of $B$.
\end{enumerate}
\end{proposition}

\subsection{The forced configuration in every generic drawing}

A drawing is generic if points are distinct, no three are collinear and
the lengths of distinct unordered pairs of distinct vertices are different.
These conditions hold on a dense open set in $(\mathbb R^2)^{V(G)}$.
Indeed, each forbidden condition is the vanishing of a nonzero homogeneous
quadratic, respectively a squared distance, an oriented double area or a
difference of squared distances. In the last case one can put one label
in the symmetric difference of the pairs away from the origin and all
others at the origin. The zero set of each such quadratic $q$ has empty
interior, since
\[
 q(p+tz)+q(p-tz)=2q(p)+2t^2q(z)
\]
and we can take $q(z)\ne0$. Intersect the finitely many open dense
complements. In particular we can impose genericity inside \emph{any}
nonempty open set of strict length inequalities.

Take a generic drawing of $G$ with a strict gap and order the ends $u,v$
of its longest edge arbitrarily. Normalize by a similarity to
$u=(0,0)$ and $v=(1,0)$, identifying labels with their points.
Write $Y=\operatorname{Cl}(G)$ and $X=\operatorname{Cl}(G-uv)$.
They are precisely the closed and strict complexes at unit distance.
Only $uv$ has length one. By choosing a new squared threshold between
the largest remaining squared edge length (including zero) and one,
we obtain a strict gap for the deletion. The second coordinate of
minimality now gives goodness of $X$.

\begin{lemma}\label{move:forced}
In every such normalized drawing the common neighbors of $u,v$ have
no vertex seeing all of them, and some edge joins opposite halves of
the common lens. After reflection across the baseline if necessary,
all vertices belong to the six classes
\[
 \{u\},\quad\{v\},\quad C,\quad M,\quad W,\quad N
\]
of Section~\ref{sec:local}, with $M,W,N$ below the baseline.
Each vertex of $W$ or $N$ has a neighbor in the other class,
and $M$ is complete to $W\cup N$.
\end{lemma}

\begin{proof}
All faces of $Y$ outside $X$ contain $uv$. Their other vertices are a
clique of common neighbors. A common neighbor seeing every common
neighbor would give a collapse to $X$ by toggling it on these faces
in decreasing order of the size of the lower partner. An empty common
neighborhood adds just the edge, covered by Lemma~\ref{lemma:glue}.
In all remaining cases $X$ is connected, since any use of $uv$ in a
path can be replaced by two edges through a common neighbor.

Each half of the common lens is a clique by Lemma~\ref{local:half}.
If there is no edge between the halves and only one is occupied, we
have already dealt with a common neighbor seeing the entire link.
If both are occupied choose representatives $b,c$, one from each.
For every face containing $uv$ and a nonrepresentative common neighbor,
toggle the representative on that neighbor's side. Such a face and
all its cofaces use the same side. The nonrepresentative persists under
the toggle. In decreasing order of lower partner size this gives relative
elementary collapses, since all proper cofaces of the lower partner
except its mate have already disappeared. The only remaining faces
outside $X$ are $uv,uvb,uvc$. These fill a disk along the cycle
$u,b,v,c,u$, whose two diagonals are absent from $X$.
The \emph{filled} space has free fundamental group by
Proposition~\ref{prop:free} applied to $Y$ and invariance under the
collapses. Proposition~\ref{prop:twocell} therefore makes it good.
All these cases contradict badness of $Y$.

We may now apply Theorem~\ref{thm:cut}. Its common summand $H$ is a
retract of $X/T$ and hence connected. This is a retraction between finite
CW spaces, since each quotient collapses a subcomplex to a point.
As $X/T\simeq X$, Proposition~\ref{prop:retract} gives goodness of $H$.
If every retained color used a proper subset of the labels, then every
$Z_f$ would be good by vertex minimality, since it is \emph{induced}.
Its trace on $S$ is nonempty and collapsible, so $Z_f/(Z_f\cap S)$
would be good as well. The wedge decomposition of $Y/S$ and
Lemma~\ref{lemma:glue} would give goodness of $Y/S\simeq Y$.
This includes the case of no retained colors.

Thus some retained color uses all labels. Both ends must be retained,
forcing its color function to be constant with value $C$.
Lemma~\ref{local:forced} gives the stated partition, completeness and
neighbor conditions. This conclusion uses the full color only to constrain
the drawing. There is no induction step on that color.
\end{proof}

\subsection{Moving a prescribed vertex}

\begin{lemma}\label{move:separator}
In the drawing of Lemma~\ref{move:forced}, both $W$ and $N$ are cliques.
For every vertex $x$ there is a nonzero vector $d$ with
\[
 (y-x)\cdot d>0\qquad(y\notin N_G[x]).
\]
\end{lemma}

\begin{proof}
For $w=(a,-h)\in W$, take a neighbor in $N$.
By Lemma~\ref{local:tip}, $w$ lies at distance less than one from
$p=(1/2,-\sqrt3/2)$ and satisfies $\sqrt3\,a<h$. Since $w$ also sees
$u$ at distance strictly below one, all of $W$ lies in a single half
of the lens on the unit base $up$. Lemma~\ref{local:half} applies.
Reflection exchanging the endpoints proves the claim for $N$.

For $x\in\{u\}\cup W$, all its nonneighbors are in the closed unit
disk about $v$, since the only class outside this disk is $W$.
Also $\|x-v\|\ge1$, so $d=v-x$ works by
\[
 2(y-x)\cdot(v-x)=\|y-x\|^2+\|v-x\|^2-\|y-v\|^2>0.
\]
Exchange $u,v$ for $x\in\{v\}\cup N$. For $x\in M$, all nonneighbors
belong to $C$, so take $d=(0,1)$. For $x\in C$, all nonneighbors lie
below the baseline, so take $d=(0,-1)$.
\end{proof}

\begin{lemma}\label{move:prescribed}
For every label $x$ there is a generic drawing of the same labelled
graph with a strict gap whose longest edge is incident to $x$.
\end{lemma}

\begin{proof}
Start in the normalized drawing above. Fix $x$ and choose $d$ as in
Lemma~\ref{move:separator}. Choose numbers $1<r<R$ smaller than every
squared length of a nonedge. Move only $x$, to $x-td$ for $t\ge0$.
For each original nonneighbor $y$ its squared distance becomes
\[
 \|y-x\|^2+2t(y-x)\cdot d+t^2\|d\|^2>R .
\]
Consider the maximum over the fixed set of \emph{all original neighbors}
\[
 m(t)=\max_{y\in N_G(x)}\|y-x+td\|^2 .
\]
This finite set is nonempty by connectivity and the existence of an
edge. The maximum is continuous, starts at most at one and tends to
infinity. Choose $t$ with $m(t)=r$.

At this instant every original edge incident to $x$ has squared length
at most $r$, and all others at most one. All nonedges have squared
length greater than $R$. Choose a maximizing neighbor $b$ of $x$.
The gap at $R$ and the inequalities making $xb$ longer than every
edge disjoint from $x$ are strict. They persist in an open neighborhood
of the resulting configuration, even if two points happen to coincide
or several incident edges attain $r$. Perturb inside this neighborhood
to a generic configuration. Its longest edge must be incident to $x$,
though the other end need no longer be $b$. The entire adjacency relation
has been preserved.
\end{proof}

\subsection{Consequences for the abstract graph}

\begin{proof}[Proof of Proposition~\ref{move:structure}]
Choose any vertex $x$. Use Lemma~\ref{move:prescribed} and normalize
again, taking $u=x$. Lemma~\ref{move:forced} applies afresh, since the
underlying labelled graph is still the chosen minimal obstruction. In
particular the deletion of this possibly different longest edge again
has a strict gap and fewer edges. No compatibility of the old and new
partitions is required. By Lemmas~\ref{move:forced} and~\ref{move:separator},
\[
 N_G(x)=(\{v\}\cup C)\,\sqcup\,(M\cup W),\qquad
 V(G)\setminus N_G[x]=N.
\]
Each of the two displayed parts of the neighborhood is a clique, as is
$N$. This proves the first assertion.

A cross edge between $C$ and $M$ and the absence of a vertex seeing the
whole common neighborhood give $|C|,|M|\ge2$. In fact, if one class were
a singleton, the end of the cross edge in the other class would see all
common neighbors. If $W$ were complete to $N$, the graph would be covered
by the two cliques $\{u,v\}\cup C$ and $M\cup W\cup N$, contrary to
Theorem~\ref{thm:two}. Take a nonadjacent pair $w\in W$, $n\in N$.
The vertex $n$ has a neighbor in $W$ different from $w$, giving
\[
 \deg_G(x)=1+|C|+|M|+|W|\ge7.
\]
The quantifier here is important. For each $x$ we chose a drawing
separately, and the degree and clique assertions concern the same graph.

If $N_G[x]\subseteq N_G[y]$ for distinct vertices, every face containing
$x$ can be paired by toggling $y$. Descending lower partner size gives
a collapse deleting $x$, contradicting minimality. In particular distinct
vertices cannot have equal closed neighborhoods.

Finally suppose $A,B$ are as in the last assertion, a homogeneous pair
of cliques. If no edge joins them, the side of size at least two gives
equal closed neighborhoods. Otherwise fix an edge $ab$ with $a\in A$,
$b\in B$. Let $D=V(G)\setminus(A\cup B)$, let $E$ consist of the vertices
of $D$ complete to both $A$ and $B$, and put
\[
 K_0=\operatorname{Cl}(G[D\cup\{a,b\}]),\qquad
 K_1=\operatorname{Cl}(G[A\cup B]),\qquad
 K_2=\operatorname{Cl}(G[E]).
\]
Use the simplicial join, so $K_1*K_2=K_1$ when $E$ is empty.
We have
\[
 \operatorname{Cl}(G)\searrow K_0\cup (K_1*K_2),\qquad
 K_0\cap(K_1*K_2)=[a,b]*K_2 .
\]
Indeed $K_1*K_2$ is the induced complex on $A\cup B\cup E$, giving
the intersection. A face outside the union contains both a vertex
of $(A\cup B)\setminus\{a,b\}$ and a vertex of $D\setminus E$.
It cannot meet both $A$ and $B$, since then every one of its outside
vertices would see both entire cliques by homogeneity. Toggle $a$ if
the face meets $A$ and $b$ otherwise. Homogeneity ensures that the
representative sees all its vertices, and both witnesses to being
outside the union persist. Every coface is still outside the union
and uses the same side. Thus the pairs give elementary collapses in
decreasing order of lower partner size.

The complex $K_0$ is connected, since projecting $A$ to $a$ and $B$
to $b$ takes edges to edges or points and fixes its vertex set. It
is good by vertex minimality. The complex $K_1$ is connected by $ab$
and good by Theorem~\ref{thm:two}, even when $A\cup B=V(G)$. The
complex $K_2$ is good by vertex minimality. Hence the join is good by
Lemma~\ref{lemma:glue} when $E$ is nonempty, and directly otherwise.
The intersection is a nonempty cone, so collapsing it exhibits the union
up to homotopy as a wedge of two good connected spaces. This contradicts
badness and rules out the homogeneous pair.
\end{proof}

\section{Closing the graph argument}\label{sec:graph}

\begin{theorem}\label{thm:closure}
Let $G$ be a finite connected graph of maximum degree at least seven.
Suppose every open neighborhood is covered by two cliques, $G$ has
no independent triple, and $N[x]\subseteq N[y]$ implies $x=y$.
Suppose also that $G$ has no homogeneous pair of disjoint nonempty
cliques with at least three vertices in their union. Then $G$ is a
power $C_n^k$ of a cycle with $0<k$ and $2k+1<n$. In particular,
$\operatorname{Cl}(G)$ is good.
\end{theorem}

\begin{proof}
Regard the ordinary simple graph as a trigraph, with every pair of
distinct vertices strongly adjacent or strongly antiadjacent according
to its edge status. The neighborhood condition makes this a quasi-line
trigraph, since every clique is strong, and the independence condition
excludes a triad. Twins would have equal closed neighborhoods.
A $W$-join would consist of two disjoint strong cliques, at least one
of size at least two, with both an edge and a nonedge across the pair
and with each outside vertex complete or anticomplete to each side
separately. This is an excluded homogeneous pair. Thus the trigraph
is slim. Chudnovsky and Seymour~\cite[statement 2.1]{CS} give two
possibilities.

In the line trigraph case the vertices have distinct labels that are
edges of a subgraph of $K_5$. Adjacent vertices have intersecting labels.
For any two-element label, at most three other labels meet it at each
of its two elements. Hence every degree is at most six, a contradiction.

In the circular interval case there are distinct points on a circle
representing the vertices and a family of closed arcs. Two distinct
vertices are adjacent exactly when they lie in a common arc, since
there are no semiadjacent pairs. Enumerate the vertices in cyclic order
as $v_i$, $i\in\mathbb Z$, with period $n=|V(G)|$. Write $i\to j$ when
$i<j<i+n$ and one defining arc contains all the points
$v_i,v_{i+1},\ldots,v_j$. For $i<j<i+n$ we have
\[
 v_i\sim v_j \quad\Longleftrightarrow\quad
 i\to j\ \text{ or }\ j\to i+n .
\]
Indeed a closed arc containing the two points contains at least one
of the two intervening circular segments. The relation $\to$ persists
on every nondegenerate subsegment and under translation by $n$.

We show that $i\to j$ implies $i+1\to j+1$. Otherwise we would have
$N[v_{i+1}]\subseteq N[v_i]$. To see this, first $v_i\sim v_{i+1}$
by $i\to j$. Write any other neighbor of $v_{i+1}$ as $v_t$ with
$i+1<t<i+n$. If $i+1\to t$ then $t\le j$, since otherwise we would
have $i+1\to j+1$. So $i\to t$. In the remaining case
$t\to i+1+n$, and this segment contains the term $v_{i+n}=v_i$.
This proves the containment and contradicts the hypothesis.

Let $k$ be the greatest positive length $j-i$ with $i\to j$.
It exists because $G$ has an edge and all lengths are less than $n$.
The shift just proved and periodicity give $i\to i+k$ for every $i$.
Hence adjacency is exactly cyclic distance at most $k$, as claimed.
If $2k+1\ge n$, this would be a complete graph on at least two
vertices, contrary to the closed-neighborhood hypothesis.

Finally apply the cycle-power calculation stated in Adamaszek and
Adams~\cite[Theorem 4.3]{AA}. For $0<k/n<1/2$ it gives
\[
 \operatorname{Cl}(C_n^k)\simeq
 \begin{cases}
 \displaystyle\bigvee^{n-2k-1} S^{2\ell}
   &\text{if }\dfrac{k}{n}=\dfrac{\ell}{2\ell+1},\\[5pt]
 S^{2\ell+1}
   &\text{if }\dfrac{\ell}{2\ell+1}<\dfrac{k}{n}
                       <\dfrac{\ell+1}{2\ell+3}.
 \end{cases}
\]
The fractions for integers $\ell\ge0$ increase from zero to a limit
of $1/2$, so these cases exhaust the range. Equality requires $\ell>0$.
In particular every sphere appearing here has positive dimension.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
If there were a counterexample, the lexicographically minimal graph of
Section~\ref{sec:move} would exist. Proposition~\ref{move:structure}
verifies each hypothesis of Theorem~\ref{thm:closure} for it.
Hence its flag complex would be good, a contradiction. In the
nonempty connected case goodness gives exactly one bouquet.
\end{proof}
\section{Which bouquets occur?}\label{sec:realize}

\begin{corollary}\label{cor:betti}
The connected nonempty finite planar Rips homotopy types are classified
by the sequences $(\beta_j)_{j\ge1}$ of positive-degree integral Betti
numbers. Every finitely supported sequence of nonnegative integers
occurs, with the same points and threshold for both conventions.
\end{corollary}

\begin{proof}
Theorem~\ref{thm:main} and cellular homology identify $\beta_j$ with
the number of $j$-spheres. Permuting matched summands gives a
homeomorphism of the bouquet models. It remains to realize a prescribed
list $D_0,\dots,D_{m-1}\ge1$. For the empty list use a singleton.

For $m\ge1$ begin with strict threshold $2$. Place points at
$(7j/4,0)$ for $0\le j\le4m-4$ and integer $j$, forming an induced
path. For each $i$ place the following $2(D_i+1)$ points on a
unit circle of center $(7i,a_i)$, specified by their displacements
from this center,
\[
 \pm\left(\frac{2t}{1+t^2},\frac{t^2-1}{1+t^2}\right),
                 \qquad t=0,\ldots,D_i .
\]
The plus sign gives $t=x/(1-y)$ for displacement $(x,y)$, and the
lists are disjoint by the signs of $x$ and the two points with $x=0$.
Let $c_i$ be the smallest vertical displacement other than $-1$.
Choose $\max(2,2-c_i)<a_i<3$. Only the bottom point can be adjacent
to the path. Its height is between one and two, so its sole path
neighbor is $(7i,0)$ since $(7/4)^2+1>4$. Different circles are
separated horizontally by at least five.

On a single circle precisely the antipodal pairs are missing.
Their flag complex allows at most one choice per pair and is the
boundary of the $(D_i+1)$-cross-polytope, hence $S^{D_i}$. For instance
the differences of the two weights per pair identify it with the
unit $\ell^1$-sphere by taking positive and negative parts for the
inverse. The path together with the edges to the bottom points is a
tree meeting each such sphere at one vertex. Collapse it to obtain
the required bouquet. Finally choose a radius strictly between the
largest edge length and two. The strict and closed rules then give
this very graph. All coordinates and the final radius can be chosen
rational by density.
\end{proof}

\begin{corollary}\label{cor:dom}
For connected nonempty finite planar Rips realizations $X,Y$,
there exist continuous maps $i:X\to Y$ and $r:Y\to X$ with
$r i\simeq\id_X$ if and only if $\beta_j(X)\le\beta_j(Y)$ for
all $j\ge1$.
\end{corollary}
\begin{proof}
Necessity follows from split injectivity on homology. For sufficiency
choose a dimension-preserving injection of summands on the bouquet
models. Inclusion followed by pinching all unselected spheres is
literally the identity on the smaller bouquet. Transport both maps
through the two homotopy equivalences.
\end{proof}
The maps in this last assertion are existential. The next example
shows why prescribing $i$ changes the conclusion.

\appendix
\section{A specified inclusion on sixteen points}\label{sec:control}

We give a small exact check on a tempting strengthening of the
single-edge argument. A connected component of the poset of faces
outside a contractible part can give a wedge summand after gluing back
its trace. Adding \emph{all} faces spanned by the vertices of this
piece may destroy injectivity of its inclusion on homology. Here is
one example with equal source and target ranks. It can be checked
using only the integers below.

\subsection{Data and face list}
Use the closed threshold $10^6$ and the following points, numbered by
the indices over the columns.
\begin{center}\small
\setlength{\tabcolsep}{4pt}
\begin{tabular}{r|rrrrrrrr}
$i$&0&1&2&3&4&5&6&7\\\midrule
$x$&0&1000000&105242&362495&638446&842959&320437&493375\\
$y$&0&0&105899&333220&298200&121085&$-731601$&$-815759$\\[4pt]
$i$&8&9&10&11&12&13&14&15\\\midrule
$x$&$-12583$&212935&792986&963619&240898&844207&528180&859619\\
$y$&$-458932$&$-655427$&$-619985$&$-422026$&$-663736$&120199&$-828604$&114820
\end{tabular}
\end{center}
Let $Y$ be the flag complex and $D=\{0,1,6,7,14\}$.
Write $U$ for the union of closed stars of members of this clique.
Encode a set $\sigma$ by its mask $\sum_{i\in\sigma}2^i$.
The closed neighborhood masks in order are
\[
\begin{array}{rrrrrrrr}
62463&60671&46975&43839&44351&48831&32711&32739\\
24541&24557&65526&65530&65509&48383&57283&64575 .
\end{array}
\]
There are $1028$ faces including the empty face. Exactly $26$ are
outside $U$. Nine of them form the following comparability component
$\mathcal P$, where adjacent inequalities denote proper containment,
\[
 1300>1296<3344>2320<2328>2312<2824>2568<2600 .
\]
Four more form the set $\mathcal D=\{1572,5156,5668,13348\}$.
The other thirteen are $37892$ and the twelve entries in these pairs,
in the displayed order,
\begin{equation}\label{eq:pairs}
\begin{array}{lll}
 (37924,46116),&(39968,48160),&(37920,46112),\\
 (38944,47136),&(47104,48128),&(46080,46084).
\end{array}
\end{equation}
For a direct enumeration compute each neighborhood mask by comparing
squared distances with $10^{12}$. For $s=0,\ldots,65535$ keep $s$
if it is a submask of the neighborhood of every set bit. Among these
keep the residual list if $s$ is a submask of none of the five
neighborhoods indexed by $D$. The short accompanying program
\code{sixteen.py} performs these tests and the relative collapses below.

Put $K$ equal to the induced complex on $D$ and all vertices in
$\mathcal P$, so it omits $12,13,15$. Its trace $A=K\cap U$ is the
union of the stars of $D$ in $K$, hence collapsible, as is $U$.
The smaller piece $B=A\cup\mathcal P$ is a subcomplex since all
subfaces off $U$ belong to the same comparability component.
Exactly one face of $K$ lies outside $B$, the tetrahedron $1572$.

\subsection{The actual map}

Delete from $Y$ the six elementary pairs in~\eqref{eq:pairs}. Each
upper face is the unique remaining strict coface of its lower face,
as is checked from the residual list alone by submask comparison.
Indeed a coface in $U$ would put its subface in $U$. The resulting
subcomplex $Y'$ contains $K$. In $Y'$ remove just the two maximal
tetrahedra $1300,37892$, leaving a subcomplex $M_Y$. In $K$ remove
$1300,1572$ to obtain $M_K$. In $B$ remove $1300$ to obtain $M_B$.
All three subcomplexes are contractible. In each case pair the eight
remaining masks of $\mathcal P$ consecutively from left to right,
beginning with $(1296,3344)$. In $M_Y$ also remove
$(1572,5668)$ and then $(5156,13348)$. These relative collapses
leave $U$ in the first case and $A$ in the other two.

Now $M_B=M_K\subseteq M_Y$. The inclusions
$B\subset K\subset Y'\subset Y$ can thus be read after collapsing
the three contractible subcomplexes. Each retained tetrahedron gives
its own sphere since its entire boundary was collapsed. Orient each
by increasing vertex order. In degree three use the bases indexed
by $1300$ in $B$, by $(1300,1572)$ in $K$ and by $(1300,37892)$
in $Y'$ and hence $Y$. The second tetrahedron of $K$ lies in $M_Y$.
The commutative squares with the quotient maps give
\[
 H_3(K\hookrightarrow Y)=
   \begin{pmatrix}1&0\\0&0\end{pmatrix},\qquad
 H_3(B\hookrightarrow Y)=
   \begin{pmatrix}1\\0\end{pmatrix}.
\]
Thus $K$ and $Y$ both have type $S^3\vee S^3$ yet the specified
inclusion has no homotopy left inverse. The inclusion of $B$ does
have one, by the same quotient maps and pinching. Homotopy extension
makes that left inverse strict.

For comparison with Theorem~\ref{thm:cut}, take $u=0,v=1$, with
the lower sign. Then $M=\{6,7,14\}$,
$C=\{2,3,4,5,13,15\}$, $W=\{8,9,12\}$, $N=\{10,11\}$.
Only $01$ attains the threshold. The opposite sign has no exclusive
vertices on its chosen side. Thus $S=U$. Every $b\in M$ sees all
of $W\cup N$, and every outer vertex participates in a triangle,
as checked from the displayed masks. Consequently the constant $C$
color keeps \emph{all} vertices, including the filling vertices
$12,13$. It is retained since $Y\ne U$. The theorem makes no
retraction claim about $K$. The common retract $Q/I$ used in the
induction is defined on the old quotient, independently of $K$.

\section{Correspondence with the formal proof}\label{sec:ledger}

\subsection{Scope and provenance}

This manuscript is primarily AI-generated. The human contributor, Tonghao Guan, selected the research question, directed exploration and requested independent verification. OpenAI ChatGPT and Codex agents, including GPT-6.3 Astra research sessions at Max and Ultra reasoning settings, developed the mathematical arguments, wrote the Lean code and verification scripts, drafted and revised the text, searched the literature, and carried out internal AI reviews. Lean 4.19.0 and the separately implemented Rust checker Nanoda checked the specified formal declarations. No complete human verification or human referee report is claimed. The contributor approved dissemination of the AI-generated result and accompanying evidence for scrutiny.
The supplied earlier direct-quotient strategy, local geometric checks
and the sixteen-point data are antecedents. The ancillary source manifest identifies the files included in this deposit. The Lean source bytes are unchanged. To reconstruct the base repository, run \code{python3 anc/restore\_base.py <newdir>}; with the pinned Lean and compiled Mathlib dependencies, set \code{LEAN} and \code{MATHLIB}, then run \code{python3 replay.py -j 3 --work build} in the reconstructed directory. The archive also contains the supplementary source trees and the declaration crosswalk. Historical logs report earlier checks, not a new run. Each statement below refers to the specified
source or log. No attribution of a human-produced proof, external peer
review, independent human validation or priority is implied.

\paragraph{Exact endpoint.}
In \code{base/source/InspectEuclidean.lean}, the declaration
\code{EdgeCut.\allowbreak{}Global.\allowbreak{}euclidean\_\allowbreak{}planar\_\allowbreak{}rips\_\allowbreak{}connected} takes
a finite set of real pairs, a real threshold, a Boolean flag and
a witness that some vertex reaches every vertex by the reflexive
transitive closure of the distinct-pair threshold relation.
Its conclusion explicitly uses the coordinate subspace of
Section~\ref{sec:main} and a \code{ContinuousMap.HomotopyEquiv}
to a singleton or a finite quotient of ordinary spheres.
For positive threshold, \code{Literal.agrees} relates the literal
square-root inequalities to the squared threshold graph.
The Boolean value true includes equality. The underlying metric
on a Lean product plays no role. In \code{StandardSphere.lean} the
parameter $d$ gives the unit sphere in $\R^{d+2}$, of dimension
$d+1$. The quotient relation is equality or joint membership in
the marked set. For both literal Euclidean endpoints nonpositive thresholds
are also allowed with all vertices retained and only distinct pairs
tested. Our statement uses $r>0$ throughout.

\paragraph{The singular model.}
In \code{SinChains.lean}, $D(n)$ consists of the nonnegative real
vectors of length $n$ summing to one. The degree-$j$ chain group
is the free abelian group on all continuous maps $D(j+1)\to X$.
The $i$th face precomposes with insertion of zero at $i$. The
differential is the alternating sum. $D(0)$ is empty and admits
one map to every $X$, giving the integral augmentation.
\code{SinHomology.lean} defines $H$ as cycles modulo boundaries,
and \code{induced} by postcomposition on simplices. Thus in positive
degrees the groups and the actual maps are ordinary singular homology.
Degree zero is reduced. \code{VerifyOrdinary.lean} separately
implements ordinary degree zero. The orientation of a simplex
boundary in \code{SinResult.lean} is the class of the alternating
boundary chain. This explicit model is the one instantiated in
the proof, which could not be justified by the formal laws of an
unspecified homology theory alone.

\paragraph{A single map through all tests.}
In \code{SinWhitehead.lean},
\code{EdgeCut.\allowbreak{}Global.\allowbreak{}basis\_\allowbreak{}comparison} starts with a path component
$A$ in the project's finite polyhedral or quotient class, a simply
connected regular cover $q:E\to A$ by a free group on finitely many
generators and the spherical bases in degrees $d+2$.
It produces a bouquet specification and a continuous
$f:W\to A$. The proposition \code{Recognition.Comparison} in
\code{SinCompare.lean} states bijectivity of the homomorphism
induced by $f$ at the mark, simple connectivity of the actual
pullback, and bijectivity of $\widetilde H_j(g)$ for every $j\ge0$.
The homomorphism uses automorphisms in the fundamental groupoid,
with the reversal of multiplication handled in \code{FreeLoops.lean}.

The formal analogue of~\eqref{eq:map} is
\code{Recognition.pull\_\allowbreak{}bijective} in \code{SinPullIso.lean}.
It defines a lift by the displayed ordered pair, applies
\code{Branch.chosen\_\allowbreak{}basis} to that family and
\code{matched\_\allowbreak{}basis} to the target, and uses
\code{induced\_\allowbreak{}comp} and equivariance on the projection.
The formal proof obtains the lifted sphere basis by singular
Mayer--Vietoris. The paper uses cellular homology. Both specify
the classes of the chosen lifts. In \code{VerifyActual.lean},
\code{RipsBridge.basis\_\allowbreak{}certificate} additionally certifies the
four CW structures, both covering maps with surjectivity, all
basepoints for $\pi_1$, ordinary $H_0$, and equivariance with
group-ring linear equivalences whose values equal the induced maps.

\paragraph{Two formal routes.}
The previously conditional \code{CoverWhitehead} concludes an
equivalence with forward map \emph{equal to} $f$.
The 347-module base proves it directly as
\code{RipsBridge.coverWhitehead} by disk lifting and descent.
\code{EdgeCut.\allowbreak{}Global.\allowbreak{}integral\_\allowbreak{}basis\_\allowbreak{}test} supplies the last
recognition premise. Earlier premises are
\code{cover\_\allowbreak{}verified}, \code{bouquet\_\allowbreak{}verified} and
\code{low\_\allowbreak{}verified}. The conclusion in
\code{PlanarRips.lean} has no topology parameter.

The sibling proof in \code{whitehead/source/DoubleWhitehead.lean}
most closely matches Section~\ref{sec:recognition}.
The theorem \code{RipsBridge.double\_\allowbreak{}whitehead} uses the four
CW structures, a bijection on $\pi_1$ at one point and the
isomorphisms on $H_{k+2}(g)$ for all $k\ge0$.
It proves equivalences with forward maps $g$ and $f$.
The recorded dependency trace for
\code{EdgeCut.\allowbreak{}Global.\allowbreak{}planar\_\allowbreak{}via\_\allowbreak{}two\_\allowbreak{}whitehead\_\allowbreak{}theorems}
contains both CW Whitehead theorems and the comparison construction.
It excludes the base descent lemma, base \code{coverWhitehead} and
the base final planar theorems tested there. The geometry, algebra
and much singular homology are shared.

\subsection{Where the proofs differ}

\begin{itemize}
\item The paper invokes \cite{Chambers} for freeness. The base proves
the needed implication by resolving flat labels on a grid in
\code{ShadowProof.lean}. No assertion of a new freeness theorem
is intended.
\item The retract and disk arguments in this paper are stated for
finite CW spaces. The formal interfaces are specialized to the
spaces needed. In particular the disk calculation uses a low-dimensional
chain argument on the relevant cover. The companion files do not
assert a separate Lean theorem in all the generality of every paper
lemma.
\item The six-point order proof uses a convex hull argument and
the order lemma for two cliques uses arcs of directions. The formal
counterparts use signed areas and determinants. The geometric
conclusions used are the same. In an internal draft the disk at $n$
was used to exclude $u$ among all six points before proving it
contained $b$. Lemma~\ref{local:six} now first omits $b$ and
uses a horizontal section to restore it.
\item The paper invokes \cite{CS,AA} with the reductions in
Section~\ref{sec:graph}. The Lean base verifies the ordinary graph
implication needed and goodness of cycle powers separately.
The multiplicity formula quoted from \cite{AA} is stronger than
the latter conclusion. The strict retraction for each retained
color follows in the paper by homotopy extension after the quotient
homeomorphism. Appendix~\ref{sec:control} is an integer calculation
with an ordinary topological argument.
\end{itemize}

\subsection{Verification ledger}

The companion file \code{crosswalk.tsv} indexes the source declarations
by topic, file and line. It is generated against the exact source bytes.
The named results can be read directly without the index.
The three source trees in the 381-module archive have distinct builds.
Here are counts from their stored project summaries and kernel logs.

\begin{center}\small
\begin{tabular}{lrrrrr}
\toprule
Tree & Modules & Axiom reports & Replayed & Skipped & Targets\\\midrule
Base &347&1401&6307&1556&14\\
Whitehead extension &23&72&170&68&16\\
Betti extension &11&29&54&10&14\\\bottomrule
\end{tabular}
\end{center}
The recorded compiler is Lean 4.19.0 (commit \code{6caaee842e94})
with Mathlib at revision\par\noindent\code{c44e0c8ee63ca166450922a373c7409c5d26b00b}.
The base was built in a fresh directory and the two extensions
separately over that base. The logs record replay through the same
Lean kernel with pinned imports. Unsafe or partial declarations
skipped by replay were listed. None was reachable in the inspected
project closures. The axiom sets of the selected targets are limited
to \code{propext}, \code{Classical.choice}, \code{Quot.sound}.
These are the prior project-side records.

\subsection{Checks performed in the independent replication and manuscript review}

\paragraph{Separate baseline job.}
A second cloud job rebuilt the frozen 347 modules in a new tree
with an independently written build driver. It reported a byte match
of the original project compiler logs and summary. It ran the supplied
project checker and also submitted the dependency union of all safe
project declarations to a new, initially empty Lean kernel environment.
The latter record starts with zero imports and zero constants and
reports $33\,335$ distinct entries including $23\,800$ theorems.
The literal Euclidean graph endpoint reaches $31\,198$ declarations
in that accounting. For 25 inspected targets the valid proof was
accepted under a fresh name and substitution of the unrelated term
\code{Nat.zero} was rejected for a type mismatch. The logs and the
exact identity of the replication archive are identified in the source
kit. These figures are from the separate replication. The present
manuscript job did not recompile the 347 modules.

This checks considerably more than rebuilding only a top-level file.
It still uses Lean 4.19.0, the object reader and kernel primitives.
The initial compilation used the pinned Mathlib compilation cache.
The check does not constitute a different kernel implementation, a
rebuild of every Mathlib source or an independent human review of
the statement.

\paragraph{Statement and independent-kernel controls.}
In the same separate job, six statements were compiled against
a reference with no project imports. In each case the existing
theorem constant alone was accepted at the independently written
type. Six altered types were rejected, including replacement of the
coordinate distance with the product distance. Rejection tests
failure of definitional equality, not falsity of a proposition.

The stock Lean4Lean check stopped at \code{Nat.gcd}, also in an
isolated standard-library test. Thus we count no complete stock
Lean4Lean pass. The separate job subsequently exported 25 selected
roots and six ascriptions for checking with the unmodified Rust
checker Nanoda 0.4.33. Its strict run reports acceptance of
$32\,358$ declarations including $23\,063$ theorems, with only
the three axioms listed above. These include the entire measured
dependency sets of the primary theorem and the literal graph
endpoint. This export covers selected targets. Its scope differs
from that of the full project run. The exporter was adapted for
Lean 4.19. A comparison against the compiled objects reports a
match on all declaration records, ignoring nonkernel metadata and
a let optimization bit. Both removal of choice from the allowlist
and replacement of the main proof pointer by that of
\code{Nat.zero} caused rejection. We inspected the records for
this manuscript. A later combined export of the two Euclidean statement routes and their equivalence was checked by Nanoda 0.4.33: 35,929 declaration records including recursors, with the same three allowed axioms. The Lean sources and selected historical verification logs are included under \code{anc/}; the large compressed export and third-party exporter are retained separately and not included in this deposit. The complete independent-kernel replay has not been rerun for this deposit. This is an additional implementation check of
exported terms. Agreement on the intended mathematical meaning
still requires reading the statements and definitions.

\paragraph{Manuscript job.}
We compared every base source between the 347 and 381 bundles and
every shared Betti source between the 381 bundle and the later
domination supplement. We compared the 347 object digests to the
manifest of the separate baseline job and used that build read-only.
Over it we compiled the eleven Betti modules and the four domination
modules in a new directory. All 39 printed axiom reports and the
compiler logs agreed with the supplement. A replay of the eleven
Betti modules was followed by a replay importing these eleven and
the base, and checking all twelve declarations of the four new
modules. Eleven are theorems. None was skipped. All ten public
theorem targets have the three listed axioms and no skipped
dependency. This fills the missing four-module replay of the
earlier supplement. The new declarations concern
Corollary~\ref{cor:dom} and do not enter the main theorem.

The index in Appendix~\ref{sec:crosswalk} gives selected links
between the mathematics and the code. Of these 207 entries,
201 were checked with Lean's \code{\#check} on the base plus the
fifteen-module supplement. Each of the other six was matched to an
axiom report in the archived Whitehead extension. That extension
was not recompiled in the manuscript job. A name check alone
does not verify the informal interpretation. The explanations
above address the maps and hypotheses separately.

\paragraph{How to read the low-dimensional interface.}
In the source, \code{low\_verified} applies to a finite downward
inclusion in which every new face has at most three vertices.
It first adds all new vertices and edges. Removing the centers of the
remaining triangles and taking their open interiors gives an open
cover in each component. In the chosen simply connected regular
cover write $A',B',C'$ for the inverse images of the punctured part,
the interiors and the overlap. Punctured disks are path connected,
so a path through an interior can be detoured through the overlap
and $A'$ is connected. Simple connectivity of $A'$ is unnecessary.
The theory for regular covers of the old good complex gives finite
projectivity of $H_1(A')$ and the higher projective modules with
spherical representatives. The essential exact sequence is
\[
 0\longrightarrow H_2(A')\longrightarrow H_2(E)
 \longrightarrow H_1(C')\longrightarrow H_1(A')
 \longrightarrow 0 .
\]
Indeed the overlaps lift as punctured disks, the interiors as disks,
and $H_1(E)=0$. The module $H_1(C')$ is finite free over the deck
ring. The surjection onto $H_1(A')$ splits, so its kernel is
projective. The surjection onto that kernel splits in turn.
For $j\ge3$ the map from $H_j(A')$ to $H_j(E)$ is an isomorphism.
In degree two sphericality is obtained on $E$ itself. Thus finite
projectivity and representation by spheres enter separately, as in
Section~\ref{sec:recognition}. The proof of Proposition~\ref{prop:twocell}
only needs a single disk and uses the shorter cellular argument.

\paragraph{Why the dependencies are not circular.}
The realization of any prescribed bouquet in Section~\ref{sec:realize}
uses only explicit point placements and the tree collapse. In the
formal route it can therefore supply freeness for bouquet models from
the already known planar freeness statement, even before classification.
The recognition criterion requires spherical \emph{module} bases,
obtained in the retract case using the equivariant maps $\sigma,\rho$.
It does not assume a decomposition of the retract. In the geometric
induction a full color is used only for constraints on the drawing.
It is never invoked as a smaller complex.

\clearpage
\section{Source declaration index}\label{sec:crosswalk}

The columns give the source module, starting line and fully qualified
declaration. Use \code{base/source/} and append \code{.lean} unless
a module has a prefix. W denotes the 23-module Whitehead extension,
B the 11-module Betti extension, and R the domination supplement.
The TSV file supplies the corresponding source digests. These entries
are reading aids, not a claim of identical proof methods at every step.

\begingroup\fontsize{8.5}{10.3}\selectfont\setlength{\tabcolsep}{4pt}
\begin{longtable}{@{}lr l@{}}
\toprule Module & Line & Declaration\\\midrule\endhead
\bottomrule\endfoot
\multicolumn{3}{@{}l}{\small\bfseries\color{accent} 1.1. Metric, realization, connectedness and sphere model}\\*
\texttt{SixPoint}&9&\texttt{OneEdgePlane.ds}\\
\texttt{OneEdgePlane}&10&\texttt{OneEdgePlane.D}\\
\texttt{Laws}&61&\texttt{EdgeCut.Global.flag}\\
\texttt{FinalReduction}&84&\texttt{EdgeCut.Global.rips}\\
\texttt{BarycentricCollapse}&28&\texttt{RipsTopology.realizationSet}\\
\texttt{BarycentricCollapse}&32&\texttt{RipsTopology.Realization}\\
\texttt{LiteralPlanar}&21&\texttt{EdgeCut.Global.Literal.points}\\
\texttt{LiteralPlanar}&29&\texttt{EdgeCut.Global.Literal.agrees}\\
\texttt{LiteralPlanarConnectivity}&113&\texttt{EdgeCut.Global.Literal.edge}\\
\texttt{LiteralPlanarConnectivity}&120&\texttt{EdgeCut.Global.Literal.connected\_iff}\\
\texttt{Bouquets}&21&\texttt{EdgeCut.Global.Bouquet.boundary}\\
\texttt{Bouquets}&24&\texttt{EdgeCut.Global.Bouquet.Sphere}\\
\texttt{Bouquets}&33&\texttt{EdgeCut.Global.Bouquet.Positive}\\
\texttt{Bouquets}&37&\texttt{EdgeCut.Global.Bouquet.Spec}\\
\texttt{Bouquets}&41&\texttt{EdgeCut.Global.Bouquet.Space}\\
\texttt{Bouquets}&102&\texttt{EdgeCut.Global.Good}\\
\texttt{Bouquets}&173&\texttt{EdgeCut.Global.Good.connected}\\
\texttt{ClosedCover}&42&\texttt{ClosedCover.rel}\\
\texttt{ClosedCover}&55&\texttt{ClosedCover.Collapse}\\
\texttt{ClosedCover}&122&\texttt{ClosedCover.Wedge}\\
\texttt{StandardSphere}&12&\texttt{RipsBridge.StandardSphere}\\
\texttt{StandardSphere}&20&\texttt{RipsBridge.sphere\_mark}\\
\texttt{StandardSphere}&54&\texttt{RipsBridge.StandardWedge}\\
\texttt{StandardSphere}&57&\texttt{RipsBridge.standard\_wedge\_homeo}\\
\texttt{PlanarEuclidean}&16&\texttt{EdgeCut.Global.euclidean\_planar\_rips}\\
\texttt{InspectEuclidean}&11&\texttt{EdgeCut.Global.euclidean\_planar\_rips\_connected}\\
\multicolumn{3}{@{}l}{\small\bfseries\color{accent} 2.1. Integral singular homology and degree zero}\\*
\texttt{SinBase}&24&\texttt{RipsSingular.Free}\\
\texttt{SinChains}&12&\texttt{RipsSingular.D}\\
\texttt{SinChains}&16&\texttt{RipsSingular.push}\\
\texttt{SinChains}&60&\texttt{RipsSingular.face}\\
\texttt{SinChains}&71&\texttt{RipsSingular.Chains}\\
\texttt{SinChains}&91&\texttt{RipsSingular.bd}\\
\texttt{SinChains}&73&\texttt{RipsSingular.post}\\
\texttt{SinHomology}&22&\texttt{RipsSingular.cycles}\\
\texttt{SinHomology}&29&\texttt{RipsSingular.boundaries}\\
\texttt{SinHomology}&32&\texttt{RipsSingular.H}\\
\texttt{SinHomology}&104&\texttt{RipsSingular.induced}\\
\texttt{SinHomology}&118&\texttt{RipsSingular.induced\_comp}\\
\texttt{SinOrientation}&38&\texttt{RipsSingular.sphereChain}\\
\texttt{SinResult}&12&\texttt{RipsSingular.orientation}\\
\texttt{SinResult}&14&\texttt{RipsSingular.integral}\\
\texttt{VerifyOrdinary}&12&\texttt{RipsBridge.OrdinaryZero}\\
\texttt{VerifyOrdinary}&18&\texttt{RipsBridge.zeroMap}\\
\texttt{VerifyOrdinary}&65&\texttt{RipsBridge.ordinary\_zero\_bijective}\\
\multicolumn{3}{@{}l}{\small\bfseries\color{accent} 2.1. Pullback, based representatives and induced maps}\\*
\texttt{BaseChange}&19&\texttt{RipsCover.Pull}\\
\texttt{BaseChange}&24&\texttt{RipsCover.pull\_surj}\\
\texttt{BaseChange}&36&\texttt{RipsCover.pullAction}\\
\texttt{BaseChange}&91&\texttt{RipsCover.pull\_cover}\\
\texttt{Deck}&16&\texttt{RipsCover.project}\\
\texttt{FreeRetract}&35&\texttt{RipsCover.inducedGroupHom}\\
\texttt{FreeLoops}&20&\texttt{EdgeCut.Global.LoopBridge.project}\\
\texttt{SinRepresentatives}&13&\texttt{RipsSingular.Recognition.rebase}\\
\texttt{SinRepresentatives}&25&\texttt{RipsSingular.Recognition.Family}\\
\texttt{SinRepresentatives}&34&\texttt{RipsSingular.Recognition.family}\\
\texttt{SinBound}&44&\texttt{RipsSingular.cw\_bound}\\
\texttt{SinClassifier}&47&\texttt{RipsSingular.Recognition.assemble}\\
\texttt{SinClassifier}&87&\texttt{RipsSingular.Recognition.classifier}\\
\texttt{SinIndex}&59&\texttt{RipsSingular.Recognition.matched\_basis}\\
\texttt{SinChosen}&47&\texttt{RipsSingular.Branch.chosen\_basis}\\
\texttt{SinLinear}&31&\texttt{RipsSingular.equivariant}\\
\texttt{SinMonodromy}&102&\texttt{RipsSingular.loopClassEndpoint\_bijective}\\
\texttt{SinPullSimple}&25&\texttt{RipsSingular.pull\_simple}\\
\texttt{SinPullSimple}&60&\texttt{RipsSingular.pull\_induced\_bijective}\\
\texttt{SinPullIso}&15&\texttt{RipsSingular.Recognition.pull\_bijective}\\
\texttt{SinCompare}&13&\texttt{RipsSingular.Recognition.Comparison}\\
\texttt{SinCompare}&25&\texttt{RipsSingular.Recognition.compare\_map}\\
\texttt{SinCompare}&43&\texttt{RipsSingular.Recognition.point\_map}\\
\texttt{SinGenerate}&66&\texttt{RipsSingular.Recognition.compare\_family}\\
\texttt{SinWhitehead}&13&\texttt{EdgeCut.Global.basis\_comparison}\\
\texttt{SinWhitehead}&27&\texttt{EdgeCut.Global.CoverWhitehead}\\
\texttt{SinWhitehead}&35&\texttt{EdgeCut.Global.basis\_of\_whitehead}\\
\multicolumn{3}{@{}l}{\small\bfseries\color{accent} 2.1 and 2.2. CW structures and the comparison square}\\*
\texttt{CellCompact}&49&\texttt{RipsBridge.Cells.lift\_lf}\\
\texttt{VerifyCW}&111&\texttt{RipsBridge.Cells.cw}\\
\texttt{VerifyActual}&17&\texttt{RipsBridge.HasCW}\\
\texttt{VerifyActual}&19&\texttt{RipsBridge.spaces}\\
\texttt{VerifyActual}&30&\texttt{RipsBridge.Square}\\
\texttt{VerifyActual}&50&\texttt{RipsBridge.actual}\\
\texttt{VerifyActual}&68&\texttt{RipsBridge.Compatible}\\
\texttt{VerifyActual}&78&\texttt{RipsBridge.compatible}\\
\texttt{VerifyActual}&89&\texttt{RipsBridge.basis\_certificate}\\
\texttt{VerifyPiOne}&130&\texttt{RipsSingular.PiOne.pull\_iff}\\
\texttt{LocalWhitehead}&58&\texttt{RipsBridge.local\_whitehead}\\
\texttt{LocalWhitehead}&69&\texttt{RipsBridge.upstairs\_equiv}\\
\texttt{LocalWhitehead}&88&\texttt{RipsBridge.both\_maps}\\
\multicolumn{3}{@{}l}{\small\bfseries\color{accent} 2.1. The two routes past Whitehead}\\*
\texttt{PlanarRips}&22&\texttt{RipsBridge.coverWhitehead}\\
\texttt{PlanarRips}&31&\texttt{EdgeCut.Global.integral\_basis\_test}\\
\texttt{W/ClassicalRecognition}&42&\texttt{RipsBridge.cw\_homological\_whitehead}\\
\texttt{W/WeakCriterion}&46&\texttt{RipsBridge.cw\_whitehead}\\
\texttt{W/DoubleWhitehead}&20&\texttt{RipsBridge.double\_whitehead}\\
\texttt{W/DoubleWhitehead}&45&\texttt{RipsBridge.double\_coverWhitehead}\\
\texttt{W/DoubleWhitehead}&57&\texttt{RipsBridge.double\_basis\_test}\\
\texttt{W/InspectDouble}&11&\texttt{EdgeCut.Global.planar\_via\_two\_whitehead\_theorems}\\
\multicolumn{3}{@{}l}{\small\bfseries\color{accent} 2.3. Freeness over the integral group ring}\\*
\texttt{Bass}&41&\texttt{RipsIntegral.bass\_basis}\\
\texttt{Bass}&62&\texttt{RipsIntegral.bass}\\
\multicolumn{3}{@{}l}{\small\bfseries\color{accent} 2.4--2.7. Retracts, low-dimensional cells and planar freeness}\\*
\texttt{FreeRetract}&75&\texttt{RipsCover.free\_retract}\\
\texttt{Pullback}&45&\texttt{RipsCover.regular\_dominates}\\
\texttt{GlobalCover}&21&\texttt{EdgeCut.Global.CoverFacts.retract}\\
\texttt{TwoChain}&18&\texttt{RipsIntegral.kernel\_splits}\\
\texttt{TwoChain}&53&\texttt{RipsIntegral.Second.basis}\\
\texttt{ShadowProof}&66&\texttt{EdgeCut.Global.shadow\_verified}\\
\texttt{AtlasExistence}&32&\texttt{EdgeCut.Global.cover\_verified}\\
\texttt{SinCalculation}&53&\texttt{EdgeCut.Global.bouquet\_verified}\\
\texttt{SinLow}&13&\texttt{EdgeCut.Global.low\_verified}\\
\texttt{SinLow}&33&\texttt{EdgeCut.Global.one\_remaining}\\
\multicolumn{3}{@{}l}{\small\bfseries\color{accent} 3.2--3.6. Lens geometry and the two frames}\\*
\texttt{Frame}&24&\texttt{EdgeCut.Plane.half}\\
\texttt{Frame}&51&\texttt{EdgeCut.Plane.color\_geom}\\
\texttt{Planar}&117&\texttt{EdgeCut.Plane.Drawing.clique}\\
\texttt{Planar}&126&\texttt{EdgeCut.Plane.Drawing.side}\\
\texttt{Planar}&137&\texttt{EdgeCut.Plane.Drawing.exclusion}\\
\texttt{Planar}&154&\texttt{EdgeCut.Plane.Drawing.noCross}\\
\texttt{Planar}&160&\texttt{EdgeCut.Plane.Drawing.noTri}\\
\texttt{Planar}&170&\texttt{EdgeCut.Plane.Drawing.color}\\
\texttt{Planar}&207&\texttt{EdgeCut.Plane.Drawing.actual}\\
\texttt{SixPoint}&175&\texttt{OneEdgePlane.six\_points}\\
\texttt{Augmentation}&19&\texttt{OneEdgePlane.p\_lower}\\
\texttt{Augmentation}&26&\texttt{OneEdgePlane.p\_upper}\\
\texttt{Augmentation}&93&\texttt{OneEdgePlane.p\_both}\\
\texttt{Augmentation}&38&\texttt{OneEdgePlane.left\_sector}\\
\texttt{Augmentation}&53&\texttt{OneEdgePlane.right\_sector}\\
\multicolumn{3}{@{}l}{\small\bfseries\color{accent} 3.7 and 3.8. Common trace and relative collapses}\\*
\texttt{Interface}&66&\texttt{EdgeCut.Graph.Q}\\
\texttt{Interface}&68&\texttt{EdgeCut.Graph.P}\\
\texttt{Interface}&69&\texttt{EdgeCut.Graph.S}\\
\texttt{Interface}&71&\texttt{EdgeCut.Graph.I}\\
\texttt{Interface}&72&\texttt{EdgeCut.Graph.J}\\
\texttt{Interface}&219&\texttt{EdgeCut.Graph.fill\_boundary}\\
\texttt{Interface}&243&\texttt{EdgeCut.Graph.J\_down}\\
\texttt{Interface}&259&\texttt{EdgeCut.Graph.old\_cut}\\
\texttt{Interface}&272&\texttt{EdgeCut.Graph.new\_cut}\\
\texttt{Peeling}&137&\texttt{EdgeCut.Graph.S\_peels}\\
\texttt{Peeling}&142&\texttt{EdgeCut.Graph.patch\_peels}\\
\texttt{Cones}&130&\texttt{EdgeCut.Graph.S\_point}\\
\texttt{Cones}&132&\texttt{EdgeCut.Graph.Z\_point}\\
\texttt{OldDisk}&209&\texttt{EdgeCut.Graph.Cross.patch\_point}\\
\texttt{OldDisk}&215&\texttt{EdgeCut.Graph.Cross.old\_actual}\\
\texttt{OldDisk}&230&\texttt{EdgeCut.Graph.Cross.actual\_retract}\\
\multicolumn{3}{@{}l}{\small\bfseries\color{accent} 3.9--3.11. Induced colors and their boundaries}\\*
\texttt{Colors}&11&\texttt{EdgeCut.Graph.Active}\\
\texttt{Colors}&16&\texttt{EdgeCut.Graph.Central}\\
\texttt{Colors}&18&\texttt{EdgeCut.Graph.Kept}\\
\texttt{Colors}&21&\texttt{EdgeCut.Graph.Z}\\
\texttt{Colors}&183&\texttt{EdgeCut.Graph.Idx}\\
\texttt{Colors}&152&\texttt{EdgeCut.Graph.cluster\_eq}\\
\texttt{Colors}&200&\texttt{EdgeCut.Graph.partition}\\
\texttt{Colors}&226&\texttt{EdgeCut.Graph.forced}\\
\texttt{Colors}&305&\texttt{EdgeCut.Graph.minimality}\\
\multicolumn{3}{@{}l}{\small\bfseries\color{accent} 3.1. Actual quotient maps, cap and homotopy extension}\\*
\texttt{RealCut}&57&\texttt{EdgeCut.Graph.common\_trace}\\
\texttt{RealCut}&72&\texttt{EdgeCut.Graph.new\_wedge}\\
\texttt{RealCut}&89&\texttt{EdgeCut.Graph.old\_wedge}\\
\texttt{RealCut}&105&\texttt{EdgeCut.Graph.common\_retract}\\
\texttt{Checkpoint}&13&\texttt{EdgeCut.Plane.Drawing.checkpoint}\\
\texttt{Checkpoint}&41&\texttt{EdgeCut.Plane.Drawing.shape\_if\_minimal}\\
\texttt{Cofibration}&244&\texttt{EdgeCut.Cofibration.extend}\\
\texttt{Cofibration}&366&\texttt{EdgeCut.Cofibration.peels\_quotient}\\
\multicolumn{3}{@{}l}{\small\bfseries\color{accent} 4.1--4.3. Two cliques and induction on columns}\\*
\texttt{TwoGeometry}&200&\texttt{EdgeCut.Global.TwoGeometry.Matrix.transitive}\\
\texttt{TwoGeometry}&253&\texttt{EdgeCut.Global.TwoGeometry.Matrix.horizontal}\\
\texttt{TwoGeometry}&351&\texttt{EdgeCut.Global.Gap.noSlash}\\
\texttt{TwoGeometry}&357&\texttt{EdgeCut.Global.Gap.noABA}\\
\texttt{TwoGeometry}&368&\texttt{EdgeCut.Global.Planar.two\_cliques}\\
\texttt{Ordered}&184&\texttt{OrderedFamily.certificate}\\
\texttt{Ordered}&448&\texttt{OrderedFamily.full\_two}\\
\texttt{NullGlue}&135&\texttt{OrderedFamily.NullGlue.wedge\_equivalence}\\
\multicolumn{3}{@{}l}{\small\bfseries\color{accent} 5.1--5.4. Deletion, motion and homogeneous pairs}\\*
\texttt{GeneralPosition}&90&\texttt{EdgeCut.Global.generic\_dense}\\
\texttt{Motion}&89&\texttt{EdgeCut.Global.first\_last}\\
\texttt{Motion}&140&\texttt{EdgeCut.Global.prescribe}\\
\texttt{Minimal}&29&\texttt{EdgeCut.Global.Last.delete\_iff}\\
\texttt{Minimal}&43&\texttt{EdgeCut.Global.Last.delete\_planar}\\
\texttt{Minimal}&55&\texttt{EdgeCut.Global.Last.fewer}\\
\texttt{Minimal}&86&\texttt{EdgeCut.Global.Minimal.force}\\
\texttt{Minimal}&109&\texttt{EdgeCut.Global.Minimal.prescribed}\\
\texttt{Minimal}&130&\texttt{EdgeCut.Global.endpoint}\\
\texttt{Minimal}&167&\texttt{EdgeCut.Global.Minimal.structural}\\
\texttt{Easy}&381&\texttt{EdgeCut.Global.SmallLink.reduction}\\
\texttt{Easy}&426&\texttt{EdgeCut.Global.small\_link}\\
\texttt{Laws}&36&\texttt{EdgeCut.Global.Laws.common}\\
\texttt{Laws}&46&\texttt{EdgeCut.Global.Laws.glue}\\
\texttt{ShapeGeometry}&60&\texttt{EdgeCut.Plane.Drawing.west\_clique}\\
\texttt{ShapeGeometry}&68&\texttt{EdgeCut.Plane.Drawing.east\_clique}\\
\texttt{ShapeGeometry}&160&\texttt{EdgeCut.Plane.Drawing.separating}\\
\texttt{Exception}&168&\texttt{EdgeCut.Plane.Drawing.cover\_or\_seven}\\
\texttt{GraphFinish}&51&\texttt{EdgeCut.Global.Minimal.nofold}\\
\texttt{GraphFinish}&59&\texttt{EdgeCut.Global.Minimal.covered}\\
\texttt{GraphFinish}&74&\texttt{EdgeCut.Global.Minimal.pairFree}\\
\texttt{Homogeneous}&318&\texttt{Homogeneous.Cross.peel}\\
\texttt{Homogeneous}&186&\texttt{Homogeneous.Cross.intersection}\\
\texttt{Homogeneous}&1024&\texttt{Homogeneous.Cross.actual\_wedge}\\
\texttt{Homogeneous}&434&\texttt{Homogeneous.Cross.project\_edge}\\
\texttt{Homogeneous}&454&\texttt{Homogeneous.Cross.connected\_base}\\
\multicolumn{3}{@{}l}{\small\bfseries\color{accent} 6.1 and 1.1. Structural alternatives and the conclusion}\\*
\texttt{CSSlim}&28&\texttt{EdgeCut.Global.structure\_verified}\\
\texttt{Exception}&55&\texttt{EdgeCut.line\_five\_degree}\\
\texttt{Circular}&153&\texttt{Circular.Model.reach\_step}\\
\texttt{Circular}&194&\texttt{Circular.Model.constant\_reach}\\
\texttt{Circular}&220&\texttt{Circular.Model.cycle\_power}\\
\texttt{CyclePowers}&20&\texttt{EdgeCut.Global.cycle\_good}\\
\texttt{CyclePowers}&35&\texttt{EdgeCut.Global.powers\_verified}\\
\texttt{GraphFinish}&93&\texttt{EdgeCut.Global.Minimal.absurd}\\
\texttt{Induction}&74&\texttt{EdgeCut.Global.Inputs.induction}\\
\texttt{PlanarRips}&34&\texttt{EdgeCut.Global.planar\_rips\_wedge\_verified}\\
\texttt{PlanarRips}&40&\texttt{EdgeCut.Global.planar\_rips\_all\_verified}\\
\texttt{PlanarRips}&45&\texttt{EdgeCut.Global.planar\_rips\_types\_verified}\\
\multicolumn{3}{@{}l}{\small\bfseries\color{accent} 7.1 and 7.2. Realization, Betti ranks and domination}\\*
\texttt{RealizeBouquet}&33&\texttt{EdgeCut.Global.realize\_positive}\\
\texttt{RealizeBouquet}&48&\texttt{EdgeCut.Global.realize\_bouquet}\\
\texttt{B/BettiPlanar}&12&\texttt{EdgeCut.Global.PlanarType.homology}\\
\texttt{B/BettiPlanar}&47&\texttt{EdgeCut.Global.planar\_betti\_complete}\\
\texttt{B/BettiPlanar}&55&\texttt{EdgeCut.Global.planar\_betti\_range}\\
\texttt{R/RankDominance}&12&\texttt{RipsBridge.model\_retract}\\
\texttt{R/RankDominance}&37&\texttt{EdgeCut.Global.PlanarType.domination}\\
\texttt{R/RankDominance}&54&\texttt{EdgeCut.Global.PlanarType.mutual\_domination}\\
\texttt{R/RankDominance}&60&\texttt{EdgeCut.Global.planar\_domination}\\
\end{longtable}
\endgroup

\clearpage
\section{Supplementary arguments}
\label{sec:reviewnotes}
The following are additional proofs and checks. The statement of
Theorem~\ref{thm:main} and the frozen project are unchanged.

\subsection{Checking the order in Lemma~\ref{local:six} by projection}
Write $c=(a,h)$ and, for $q=(x,y)$ with $y<h$, define
\[
 s(q)=a+\frac{h(x-a)}{h-y},\qquad t(q)=\frac1{h-y}.
\]
The first coordinate is the abscissa at which the ray from $c$ through
$q$ meets the base line. This change of coordinates sends segments onto
segments. Indeed the new weights in a convex combination are the old
weights times the positive affine denominators, renormalized. Its
inverse sends $(s,t)$ to $(a+(s-a)/(ht),h-1/t)$. At fixed $s$, smaller
$t$ means farther from $c$.

One has $0<s(b)<1$. If $s(w)\le0$, convexity of the unit disk about
$n$, which contains $c,w,v$, would put $u$ in that disk. Hence
$s(w)>0$, and by reflection $s(n)<1$. Also $s(w)<1$ and $s(n)>0$
since $w_x<1/2<n_x$ and $0<a<1$.

Suppose $s(n)\le s(b)$. Then the ray from $c$ through $n$ meets $ub$
at some $q$. The unit disk at $u$ contains $c,u,b$ but misses $n$,
so $n$ lies beyond $q$. In coordinates with origin $c$, we have
$q=\lambda n$ for $0<\lambda<1$. Yet
\[
 2u\cdot n<|u|^2<2u\cdot b,\qquad |u|^2<2u\cdot u .
\]
The inequalities use only $cn<1<un$ and $ub<1<cb$.
The whole segment $ub$ has $2u\cdot q>|u|^2$, a contradiction.
Reflection gives $s(w)<s(b)$. Thus
$0<s(w)<s(b)<s(n)<1$.

At $s(w)$, the transformed point $w$ lies strictly below the
transformed chord $ub$, because the unit disk at $v$ contains $c,u,b$
and misses $w$. At $s(b)$, the transformed point $b$ lies strictly
below the chord $wn$, because the unit disk at $c$ contains $w,n$
and misses $b$. The two graphs therefore cross in the open interval
$(s(w),s(b))$. Reflection gives the other crossing. The two triangle
inequalities at the end of Lemma~\ref{local:six} now apply.

\subsection{A second way to obtain the summand in Proposition~\ref{prop:retract}}
As in the proposition work with a connected $T$, a bouquet $D$,
maps $i:T\to D$, $r:D\to T$ and a homotopy from $\id_T$ to $ri$.
Write $E,U$ for the two universal covers and $F,G$ for their respective
left deck groups. Choose a lift $I:E\to U$ of $i$ after precomposition
with the covering projection. Lift the homotopy starting at $\id_E$
to $H$. Choose $J:U\to E$ lifting the corresponding composite for $r$
by imposing $J(I(e))=H_1(e)$ at one point. By uniqueness $JI=H_1$.
For $\gamma\in F$, $\delta\in G$ there are unique deck transformations
$\phi(\gamma),\psi(\delta)$ with
\[
 I(\gamma x)=\phi(\gamma)I(x),\qquad J(\delta y)=\psi(\delta)J(y).
\]
Uniqueness gives homomorphisms. The homotopy $H$ is equivariant by
path lifting, so freeness gives $\psi\phi=\id_F$. In particular $F$
is free by Nielsen--Schreier and finitely generated.

Put $R=\Z[F]$, $S=\Z[G]$ and let $R$ carry the right $S$-action
$a\cdot s=a\psi(s)$ by linear extension. For $j\ge2$ use the maps
\[
 H_j(E)\xrightarrow{\ \alpha\ } R\otimes_S H_j(U)
      \xrightarrow{\ \beta\ } H_j(E),\qquad
 \alpha(x)=1\otimes I_*x,\quad \beta(a\otimes y)=aJ_*y .
\]
The first is left $R$-linear by $\psi\phi=\id_F$ and the second
is balanced by $J_*(sy)=\psi(s)J_*y$. The composite is the identity.
The middle module is finite free, by tensoring the actual lifted sphere
basis of the bouquet cover. This tensors homology groups directly, so
there is no flatness premise. Apply Lemma~\ref{lem:bass}. The images
under $\beta$ of the translated sphere classes are spherical and span.
Pinching and orientation reversal give spherical representatives for
all classes, so Proposition~\ref{prop:recognition} finishes the proof.

\subsection{A visible nullhomotopy in Appendix~\ref{sec:control}}
Write $[i,j]_0$ for a pair of isolated vertices. The eight labels of
\[
 L=[0,10]_0*[2,7]_0*[5,6]_0,\qquad \Sigma=L*[1,9]_0
\]
give precisely the displayed missing pairs. Thus $\Sigma$ is an
induced $S^3$ in $K$. Fix these eight labels and send
\[
 3\mapsto2,\quad4\mapsto2,\quad8\mapsto9,\quad11\mapsto10,\quad14\mapsto7 .
\]
The two inverse images of each missing pair have no edges between
them, by the neighborhood masks. This is a simplicial retraction
$K\to\Sigma$. Adding $12,13$ gives the full induced complex
$L*(1\text{--}13\text{--}12\text{--}9)$, since the four vertices form
that path and are complete to $L$. The path is a cone on its endpoints
up to subdivision. Its join with $L$ is a $4$-ball with boundary
$\Sigma$. Hence the copy of $\Z$ split off by $\Sigma$ in $H_3(K)$
dies in $Y$, and the specified inclusion cannot admit a homotopy left
inverse. This argument also kills the corresponding split generator
of $\pi_3$.


\begin{thebibliography}{10}
\bibitem{AA}
M. Adamaszek and H. Adams,
\emph{The Vietoris--Rips complexes of a circle},
Theorem 4.3. \href{https://arxiv.org/pdf/1503.03669}{arXiv:1503.03669}.

\bibitem{AFV}
M. Adamaszek, F. Frick and A. Vakili,
\emph{On homotopy types of Euclidean Rips complexes},
Problem 7.3. \href{https://arxiv.org/pdf/1602.04131}{arXiv:1602.04131}.

\bibitem{ABV}
H. Adams, J. Bush and \v Z. Virk,
\emph{The connectivity of Vietoris--Rips complexes of spheres},
Question 9. \href{https://arxiv.org/pdf/2407.15818}{arXiv:2407.15818}.

\bibitem{Bass}
H. Bass, \emph{Projective modules over free groups are free},
J. Algebra \textbf{1} (1964), 367--373.
\href{https://doi.org/10.1016/0021-8693(64)90016-X}{DOI 10.1016/0021-8693(64)90016-X}.

\bibitem{Chambers}
E. W. Chambers, V. de Silva, J. Erickson and R. Ghrist,
\emph{Rips complexes of planar point sets}, Corollary 3.2.
\href{https://arxiv.org/pdf/0712.0395}{arXiv:0712.0395}.

\bibitem{CS}
M. Chudnovsky and P. Seymour,
\emph{Claw-free graphs VII. Quasi-line graphs},
statement 2.1 and the preceding definitions.
\href{https://web.math.princeton.edu/~pds/papers/claws7/paper.pdf}{Authors' manuscript}.

\bibitem{Hatcher}
A. Hatcher, \emph{Algebraic Topology}, Cambridge University Press,
2002. \href{https://pi.math.cornell.edu/~hatcher/AT/AT.pdf}{Online text},
Chapters 0--4, especially Proposition 4.1, Theorem 4.5 and Corollary 4.33.

\bibitem{HA}
C. Hog-Angeloni, \emph{A short topological proof of Cohn's theorem},
\href{https://doi.org/10.1007/BFb0084454}{DOI 10.1007/BFb0084454}.

\bibitem{SK}
V. Sipani and R. Kasilingam, \emph{On the classification of Planar-Rips
complexes and their corresponding unit disk graphs}, Conjecture 1.2.
\href{https://arxiv.org/pdf/2406.01082}{arXiv:2406.01082}.
\end{thebibliography}
\end{document}